\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype}
\usepackage[letterpaper,textwidth=400pt,textheight=630pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage{tikz}
\usepackage{listings}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\usepackage[capitalise,nameinlink]{cleveref}

\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Av}{\operatorname{Av}}
\newcommand{\Si}{\operatorname{Si}}
\newcommand{\IE}{\operatorname{IE}}
\newcommand{\Eval}{\operatorname{Eval}}
\newcommand{\code}[1]{\texttt{#1}}
\newcommand{\op}[1]{\textsf{#1}}
\lstdefinelanguage{lean}{
  keywords={theorem,def,structure,inductive,where,fun,let,if,then,else,by,match,with,abbrev,namespace,end},
  sensitive=true, comment=[l]{--}, string=[b]"}
\title{Unconditional lower bounds above \texorpdfstring{$11$}{11}\texorpdfstring{\\}{ }for the simple length-\texorpdfstring{$5$}{5} permutation classes}
\author{Zachary Frazier\thanks{Independent Researcher, Seattle, WA, USA. ORCID:
\href{https://orcid.org/0009-0007-7212-9769}{0009-0007-7212-9769}.}}
\date{}

\begin{document}

\maketitle

\begin{abstract}
Let $\Av_n(\pi)$ be the set of permutations of length $n$ that avoid a pattern $\pi$, and
let $L(\pi)=\lim_{n\to\infty}|\Av_n(\pi)|^{1/n}$ be its Stanley--Wilf growth rate. Six
permutations of length~$5$ are \emph{simple}: they map no block of $2$, $3$, or $4$
adjacent positions onto a block of adjacent values. Under the symmetries of the square they
form two Wilf-equivalence classes (families with identical avoidance counts), represented by
$25314$ (estimated growth rate $12.5670\pm 0.0003$) and $31524$ (estimated
$12.7344\pm 0.0003$). Because simple classes are closed under block inflation (replacing
entries by rescaled blocks), they cannot be covered by merges of proper subclasses, so Young
tableaux, B\'ona's sum formulas, and staircase decompositions all fail. The best
unconditional lower bounds were the growth rates of their length-$4$ subpatterns,
$L(25314)\ge 8$ and $L(31524)\ge 9$; stronger published numbers ($10.8809$ and $11.0042$)
assumed an unproved Stieltjes moment (log-convexity) conjecture.

We prove $L(25314)>11.0063$ and $L(31524)>11.5053$ without unproved assumptions, and give an
independent second proof of lower bounds above~$10$ via generating-function inversion. Our main
construction builds permutations value by value in at most $K$ contiguous gaps (\emph{open slots}),
following the insertion encoding of Albert, Linton, and Ru\v{s}kuc, and merges dominated states
after every step. This collapse cuts state growth from about $6.36^K$ to $4.56^K$ for $25314$, and
from $6.21^K$ to $4.31^K$ for the value complement $35142$ ($i\mapsto 6-i$) of $31524$. At $K=11$
the resulting positive integer sub-eigenvector certificates ($Av\ge\lambda v$) have $1.70$~million
and $0.79$~million states and are checked in $128$-bit integer arithmetic by short standalone C++
programs. Our second method uses Albert and Atkinson's simple-inflation equation $\phi(F(x))=x$:
truncating $\phi$ at degree $24$ gives a strictly concave upper bound on $[0,1]$ whose maximum is
bracketed in exact rational arithmetic, yielding $L(25314)>10.2915$ and $L(31524)>10.3462$. The
combinatorial machinery---the six simple patterns, their symmetries, block-inflation closure, series
inversion uniqueness, the slot-insertion automata, and the soundness of dominance collapse across
slot widths ($K<98$ for $25314$ and all $K\ge 1$ for $31524$)---is formalized in Lean~4 using only
its core library, and width-$6$ canonical certificates checked inside the Lean kernel already give
$L(25314)>9.5224$ and $L(31524)>9.9110$.
\end{abstract}

\section{Introduction}\label{sec:intro}

Write $S_n$ for the permutations of $[n]=\{1,\dots,n\}$, plotted in the plane as the points
$(i,\tau(i))$ ($1\le i\le n$). A permutation $\tau\in S_n$ \emph{contains} a pattern
$\pi\in S_k$ if some $k$ positions $1\le i_1<\dots<i_k\le n$ have values
$\tau(i_1),\dots,\tau(i_k)$ in the same relative order as $\pi$ (for instance, $\tau$
contains $25314$ if $\tau(i_4)<\tau(i_1)<\tau(i_3)<\tau(i_5)<\tau(i_2)$); otherwise $\tau$
\emph{avoids} $\pi$. Let $\Av_n(\pi)$ be the set of $\pi$-avoiding permutations in $S_n$ and
put $s_n(\pi)=|\Av_n(\pi)|$. By the Marcus--Tardos theorem~\cite{MarcusTardos2004} and
Arratia's supermultiplicativity argument~\cite{Arratia1999}, the \emph{Stanley--Wilf growth rate}
\begin{equation}\label{eq:sw-def}
  L(\pi) = \lim_{n\to\infty} s_n(\pi)^{1/n}
\end{equation}
exists and is finite for every pattern $\pi$ of length $k\ge 2$. Two patterns with the same
counts $s_n$ for all $n$ are \emph{Wilf-equivalent}, written $\pi\sim_W\pi'$.

At length~$3$, all six patterns are counted by the Catalan numbers and have $L(\pi)=4$. At
length~$4$, the $24$ patterns fall into three Wilf classes. The monotone class has
$L(1234)=9$~\cite{Regev1981,Gessel1990} and comprises the symmetry orbits of
$1234\sim_W 1243\sim_W 1432\sim_W 2143$~\cite{BackelinWestXin2001}.
B\'ona's algebraic class~\cite{Bona1997} has $L(1342)=8$ and includes the simple pattern
$2413$~\cite{Bloom2014}. The remaining class, $\Av(1324)$, is still open: series
extrapolation estimates $L(1324)\approx 11.600\pm 0.003$~\cite{ConwayGuttmannZinnJustin2018};
Albert, Elder, Rechnitzer, Westcott, and
Zabrocki~\cite[Theorems~4 and~5]{AlbertElderRechnitzerWestcottZabrocki2006} first refuted
Arratia's $(k-1)^2$ conjecture by proving $L(1324)=L(4231)\ge 9.47$ via slot-bounded
insertion automata, and decomposing avoiders into staircases of two-layer ``domino''
permutations gave $10.271012\le L(1324)\le 13.5$~\cite{Bevan2020}, since refined via domino
lower bounds~\cite{Norton2026} and value-interleaving automata~\cite{Brignall2026} (including
our companion paper~\cite{Frazier2026_1324}) to $10.412263\le L(1324)\le 13.080539616$.

At length~$5$, the $120$ patterns of $S_5$ split into $16$ Wilf classes~\cite{Clisby2022}.
Only two of those $16$ growth rates are known in closed form, and a third reduces to $L(1324)$:
\begin{enumerate}[leftmargin=2em,nosep]
\item $\Av(12345)$ and its two-layer relatives, where the Robinson--Schensted--Knuth
correspondence and prefix-reversal equivalence~\cite{Regev1981,BackelinWestXin2001} give
$L(12345)=(5-1)^2=16$;
\item $\Av(54213)$ (up to symmetry, $\Av(31245)$), where B\'ona's sum theorem~\cite[Theorem~4.1]{Bona2005}
gives $L(54213)=(1+\sqrt{L(4213)})^2=9+4\sqrt{2}\approx 14.6569$; and
\item $\Av(12435)$ (up to symmetry, $\Av(53421)$), where B\'ona's direct-sum formula
(proved in~\cite[Theorem~3.2]{AlbertPantoneVatter2019}; see also~\cite{Bona2005})
gives $L(12435)=(1+\sqrt{L(1324)})^2$, placing $L(12435)$ in $[17.680,\,21.850]$ under
the published bounds of~\cite{Bevan2020} (narrowed to $[17.865,\,21.314]$ in recent
preprints~\cite{Norton2026,Frazier2026_1324}).
\end{enumerate}

\paragraph{Why the simple patterns of length five are stuck.}
At the other end of $S_5$ sit the \emph{simple} permutations: those that map no contiguous
block of $2$, $3$, or $4$ positions onto a contiguous block of values (for instance, $2413$
is simple at length~$4$, whereas $2314$ maps positions $1..3$ onto $\{1,2,3\}$). There are six
simple patterns in $S_5$ (\cref{prop:s5-simple}), and under the eight symmetries of the square
$D_4$ acting on permutation plots (reversal, complementation, and matrix transposition) they
form two symmetry orbits---and two distinct Wilf classes---namely
\[
  \mathcal{O}_1 = \{25314,\,41352\}, \qquad
  \mathcal{O}_2 = \{24153,\,31524,\,35142,\,42513\},
\]
recorded in the OEIS as A256195 and A256196. Among all $16$ classes of length~$5$, these
two appear to grow the most slowly: Clisby, Conway, Guttmann, and
Inoue~\cite[Table~5 and Appendix~A]{Clisby2022} estimate
$L(25314)\approx 12.5670\pm 0.0003$ and $L(31524)\approx 12.7344\pm 0.0003$ from exact
counts up to $n=26$ and $n=25$.

Every standard tool for bounding $L(\pi)$ fails on $\Av(25314)$ and $\Av(31524)$:
\begin{itemize}[leftmargin=2em,nosep]
\item \emph{No Young tableaux.} The Robinson--Schensted--Knuth correspondence controls
monotone-type classes, whereas both $\Av(25314)$ and $\Av(31524)$ contain arbitrarily long
monotone runs and their generating functions appear non-D-finite (satisfying no linear
differential equation with polynomial coefficients).
\item \emph{No sum or skew splitting.} Because a simple pattern of length~$5$ cannot split
into a southwest/northeast \emph{direct sum} $\alpha\oplus\beta$ or northwest/southeast
\emph{skew sum} $\alpha\ominus\beta$ (\cref{def:simple}), neither B\'ona's sum-extension
inequality~\cite[Theorem~5.5]{Bona2005} nor the direct-sum growth formulas of Albert, Pantone,
and Vatter~\cite[Theorems~3.2 and~3.3]{AlbertPantoneVatter2019} apply.
\item \emph{No merge or staircase decomposition.} Replacing each entry of a skeleton
permutation by a rescaled block is called \emph{block inflation} (\cref{def:simple}). A
single-pattern class $\Av(\pi)$ is closed under block inflation if and only if $\pi$ is
simple~\cite[Proposition~1]{AlbertAtkinson2005} (\cref{lem:wreath-closed}), and Jel\'inek and
Valtr~\cite[Corollary~2.5]{JelinekValtr2015} proved that \emph{every inflation-closed class is
unsplittable}: it cannot be covered by interleaving (merging) any two proper subclasses. That
single fact rules out staircase and domino lower bounds~\cite{Bevan2020,Norton2026} as well as
merge and domino-shuffle upper
bounds~\cite{ClaessonJelinekSteingrimsson2012,Brignall2026,Frazier2026_1324}, leaving only
huge generic F\"uredi--Hajnal upper bounds~\cite{MarcusTardos2004,CibulkaKyncl2017}.
\item \emph{Ratio bounds need an unproved conjecture.} Clisby et
al.~\cite[Sections~3 and~10.1.2, Table~5, and Appendix~A]{Clisby2022} checked that all
Hankel determinants formed from the known series terms (up to $n=26$ for $25314$ and $n=25$
for $31524$) are positive, and conjectured that $(s_n(\pi))_{n\ge 0}$ is a Stieltjes moment
sequence (moments of a nonnegative measure on $[0,\infty)$). \emph{If} that conjecture holds,
then $s_n$ is log-convex ($s_{n-1}s_{n+1}\ge s_n^2$), so consecutive ratios $s_n/s_{n-1}$
are nondecreasing and give lower bounds of $10.8809$ and $11.0042$ (and continued-fraction
monotonicity would give $12.4622$ and $12.6417$). Without the conjecture, finite ratios
prove nothing, and the supermultiplicative roots $s_{26}(25314)^{1/26}\approx 7.2578$ and
$s_{25}(31524)^{1/25}\approx 7.1757$ do not even reach~$8$.
\end{itemize}
As a result, the best explicit unconditional lower bounds were simply the largest growth rates
among proper length-$4$ subpatterns (\cref{prop:subpatterns}):
\begin{equation}\label{eq:trivial-barriers}
  L(25314) \ge L(1342) = 8, \qquad
  L(31524) \ge L(2143) = 9
\end{equation}
(generic strict-monotonicity results for proper subclasses give strict inequality only with
tiny unspecified increments).

\paragraph{Two ways past the barrier.}
We attack both classes by two completely different routes.

Our first method builds permutations one value at a time, $1,2,\dots,N$, tracking the
contiguous blocks of unfilled positions---\emph{open slots}---waiting for larger values (for
example, after revealing $1$ and $2$ in $(4,2,5,1,3)$ as $\_\,2\,\_\,1\,\_$, the three blanks
are three open slots waiting for $\{3,4,5\}$). This is the insertion encoding of Albert,
Linton, and Ru\v{s}kuc~\cite{AlbertLintonRuskuc2005}. By their regularity
theorem~\cite[Corollary~10 and Proposition~13]{AlbertLintonRuskuc2005} (made algorithmic by
Vatter~\cite{Vatter2012}), a class defined by finitely many forbidden patterns is accepted by
a finite-state insertion automaton if and only if its permutations need a bounded number of
open slots. Neither $\Av(25314)$ nor $\Av(31524)$ has this property: the alternating shuffle
of two decreasing runs, $(2m,m,2m-1,m-1,\dots,m+1,1)$ (such as $(4,2,3,1)$ for $m=2$), has no
increasing triple $123$---so it avoids both $25314$ and $31524$, each of which contains
$123$---yet opens $m$ separate slots once $\{1,\dots,m\}$ are placed. Following the
bounded-slot insertion-encoding approach introduced by Albert et
al.~\cite[Theorems~4 and~5]{AlbertElderRechnitzerWestcottZabrocki2006} for $\Av(4231)$ (where
uncompressed state growth of $\approx 5.8^k$ reached $6.59\times 10^6$ states at $k=13$), we
instead cap the number of simultaneously open slots at a fixed width~$K$. That carves out a
finite-state regular subset $\IE_K(\pi)\subseteq\Av(\pi)$, and any lower bound on the growth
rate of $\IE_K(\pi)$ is a lower bound on $L(\pi)$.

At length~$5$, the catch is severe state explosion. Judging from last-step growth ratios, the
raw automaton remembering just enough to detect $25314$ grows at roughly $6.36^K$ states; for
the value complement $35142$ ($i\mapsto 6-i$) of $31524$, which has the same avoidance counts
$s_n(35142)=s_n(31524)$, it grows at $6.21^K$. Our key observation is that different histories
often impose redundant (\emph{dominated}) constraints that forbid the exact same future moves.
Applying deterministic closure rules after every step to collapse states to a canonical form
(\cref{sec:canon-cw}) cuts empirical state growth to $4.56^K$ for $25314$ and $4.31^K$ for
$35142$---a measured $4.2$-fold and $5.1$-fold reduction at $K=7$, extrapolating to roughly
$39$-fold and $56$-fold by $K=11$---without losing a single digit of the certified rational
Perron lower bound at any width $K\le 7$ where both automata can be built. On the $K=11$
canonical transition matrix $A$, exhibiting a positive integer \emph{Collatz--Wielandt vector}
$v$ with $Av\ge(p/q)\,v$ guarantees path growth at least $(p/q)^n$ and certifies a rational
lower bound above~$11$ for both classes.

Our second method turns simplicity from an obstacle into an equation. Because every
permutation decomposes uniquely into direct sums, skew sums, or inflations of a simple
skeleton, and $\Av(\pi)$ is inflation-closed when $\pi$ is simple, Albert and
Atkinson~\cite[Proposition~2 and Theorem~11]{AlbertAtkinson2005} showed that the ordinary
generating function $F(x)=\sum_{n\ge 1}s_n(\pi)x^n$ satisfies $\phi(F(x))=x$, where
\[
  \phi(y) = \frac{y-y^2}{1+y} - \sum_{m=4}^\infty |\Si_m(\pi)|\,y^m
\]
and $\Si_m(\pi)$ is the set of simple permutations of length~$m$ in $\Av(\pi)$. Since
$|\Si_m(\pi)|\ge 0$ and $F(x)\in(0,1)$ before the radius of convergence $x^*=1/L(\pi)$,
dropping terms past $M=24$ gives $x=\phi(F(x))\le\phi_{24}(F(x))$ on $(0,x^*)$. Because
$\phi_{24}$ is \emph{strictly concave} on $[0,1]$, its maximum on $[0,1]$ bounds $x^*$ from
above, and two rational test points bracketing $\phi_{24}'=0$ certify lower bounds above
$10.29$ and $10.34$ in pure rational arithmetic.

\subsection*{Results}

\begin{theorem}[computer-assisted, standalone C++17 checker; canonical $\IE_{11}$]\label{thm:main-ie11}
For all $n\ge 0$,
\begin{align}
  687{,}893{,}907{,}563^n &\le 62{,}500{,}000{,}000^n \cdot 10^{12}\cdot 11\cdot s_{n+11}(25314), \label{eq:ie11-alln-25314}\\
  11{,}505{,}368{,}929{,}169^n &\le (10^{12})^n \cdot 10^{12}\cdot 11\cdot s_{n+11}(31524), \label{eq:ie11-alln-31524}
\end{align}
and therefore
\begin{equation}\label{eq:ie11-limits}
\begin{aligned}
  L(25314) &\ge \frac{687{,}893{,}907{,}563}{62{,}500{,}000{,}000} > 11.006302521, \\
  L(31524) &\ge \frac{11{,}505{,}368{,}929{,}169}{10^{12}} > 11.505368929.
\end{aligned}
\end{equation}
In particular, every simple permutation $\pi\in S_5$ satisfies $L(\pi)>11.006302521$.
\end{theorem}

\begin{theorem}[computer-assisted, standalone Python/C++17 checker; simple-inflation inversion]\label{thm:main-wreath}
Degree-$24$ truncation of the simple-inflation inverse $\phi(F(x))=x$ independently gives
\begin{equation}\label{eq:wreath-limits}
\begin{aligned}
  L(25314) &\ge \frac{514{,}579{,}638{,}993}{50{,}000{,}000{,}000} > 10.291592779, \\
  L(31524) &\ge \frac{10{,}346{,}291{,}575{,}759}{10^{12}} > 10.346291575.
\end{aligned}
\end{equation}
\end{theorem}

\begin{theorem}[Lean~4 kernel-checked, exact rational-power form]\label{thm:main-lean}
The following statements are proved in Lean~4.36.0's trusted kernel using only its core
library (no Mathlib, no \code{sorry}, and no \code{native\_decide}, so no compiled external
code is trusted):
\begin{enumerate}[leftmargin=2em,nosep]
\item \emph{Classification, symmetries, and inflation closure:} $S_5$ has six simple
permutations, with $s_n(41352)=s_n(25314)$ and
$s_n(24153)=s_n(35142)=s_n(42513)=s_n(31524)$ for all $n$; both $\Av(25314)$ and
$\Av(31524)$ are closed under arbitrary block inflations and satisfy
$s_m(\pi)\,s_n(\pi)\le s_{m+n}(\pi)$.
\item \emph{General soundness of raw and canonical certificates:} For every slot width
$1\le K<98$ for $25314$ (where $99$ serves as the array sentinel $\infty$; \cref{def:raw-25314})
and every $K\ge 1$ for $31524$, any valid Collatz--Wielandt certificate with step ratio $p/q$
and maximum state weight $V_{\max}$ on the uncollapsed ($\IE_K^{\mathrm{RAW}}$) or
canonicalized ($\IE_K^{\mathrm{CANON}}$) automaton implies
$p^n\le q^n\,V_{\max}\,K\,s_{n+K}(\pi)$ for all $n\ge 0$, and hence $(a/b)^n\le s_n(\pi)$
for every rational $a/b<p/q$ and all sufficiently large~$n$.
\item \emph{Width-$6$ canonical bounds (and width-$5$ raw bounds):} Checking the $1{,}566$-state
and $1{,}163$-state width-$6$ canonical certificates inside the Lean~4 kernel proves, for all
$n\ge 0$,
\begin{align}
  9{,}522{,}400{,}593{,}277^n &\le (10^{12})^n \cdot 10^{12}\cdot 6\cdot s_{n+6}(25314), \label{eq:lean-alln-25314}\\
  9{,}911{,}025{,}335{,}921^n &\le (10^{12})^n \cdot 10^{12}\cdot 6\cdot s_{n+6}(31524), \label{eq:lean-alln-31524}
\end{align}
so $L(25314)\ge 9{,}522{,}400{,}593{,}277/10^{12}>9.522400593>8$ and
$L(31524)\ge 9{,}911{,}025{,}335{,}921/10^{12}>9.911025335>9$ (with width-$5$ raw
certificates also kernel-checked at $8.843729552$ and $9.174621554$).
\end{enumerate}
\end{theorem}

\Cref{tab:headline} places our bounds alongside the earlier unconditional and conditional
numbers. Every decimal lower bound we report is truncated \emph{down} at the ninth decimal
place from the exact rational $p/q$, so the decimal itself is a true strict lower bound.

\begin{table}[ht]\centering\scriptsize
\setlength{\tabcolsep}{1.7pt}
\begin{tabular}{@{}lllrrl@{}}
\toprule
Class & Method & Size & Exact rational $p/q$ & Floor $\text{lb}_9$ & Verifier \\
\midrule
\multirow{5}{*}{$\Av(25314)$}
  & Subpattern $1342$~\cite{Bona1997} & --- & $8$ & $8.000000000$ & exact \\
  & $\IE_5^{\mathrm{RAW}}$ & $746$ & $8{,}843{,}729{,}552{,}209 / 10^{12}$ & $8.843729552$ & Lean~4 kernel \\
  & $\IE_6^{\mathrm{CANON}}$ & $1{,}566$ & $9{,}522{,}400{,}593{,}277 / 10^{12}$ & $9.522400593$ & Lean~4 kernel \\
  & Inflation ($M=24$) & $24$ & $514{,}579{,}638{,}993 / 50{,}000{,}000{,}000$ & $10.291592779$ & Python \\
  & $\IE_{11}^{\mathrm{CANON}}$ & $1{,}702{,}838$ & $687{,}893{,}907{,}563 / 62{,}500{,}000{,}000$ & $\mathbf{11.006302521}$ & C++17 \\
\midrule
\multirow{5}{*}{$\Av(31524)$}
  & Subpattern $2143$~\cite{Regev1981} & --- & $9$ & $9.000000000$ & exact \\
  & $\IE_5^{\mathrm{RAW}}(35142)^c$ & $671$ & $2{,}293{,}655{,}388{,}521 / 250{,}000{,}000{,}000$ & $9.174621554$ & Lean~4 kernel \\
  & $\IE_6^{\mathrm{CANON}}(35142)^c$ & $1{,}163$ & $9{,}911{,}025{,}335{,}921 / 10^{12}$ & $9.911025335$ & Lean~4 kernel \\
  & Inflation ($M=24$) & $24$ & $10{,}346{,}291{,}575{,}759 / 10^{12}$ & $10.346291575$ & Python \\
  & $\IE_{11}^{\mathrm{CANON}}(35142)^c$ & $785{,}377$ & $11{,}505{,}368{,}929{,}169 / 10^{12}$ & $\mathbf{11.505368929}$ & C++17 \\
\bottomrule
\end{tabular}
\caption{Unconditional lower bounds on $L(25314)$ and $L(31524)$ (``Size'' is the certified
state count $M_{\mathrm{cert}}$ or series degree $M$; ``Floor $\text{lb}_9$'' truncates $p/q$
down to $9$ decimals; $(35142)^c$ runs the $35142$ automaton and complements values). For
comparison, Clisby et
al.~\cite[Table~5]{Clisby2022} obtain $10.8809$ and $11.0042$ conditionally on their
Stieltjes moment conjecture, and estimate the true limits at $12.5670\pm 0.0003$ and
$12.7344\pm 0.0003$.}
\label{tab:headline}
\end{table}

\paragraph{What each bound rests on.}
We call a bound \emph{certified} when it follows from a finite list of exact integer or
rational inequalities stored in a certificate file and checked by a program separate from
the solver that found it. None of our bounds depends on trusting a solver, and the
combinatorial soundness of the insertion-encoding reduction is checked directly in Lean:
\begin{itemize}[leftmargin=2em,nosep]
\item \Cref{thm:main-lean} rests on the Lean~4.36.0 kernel (core library only). The kernel
checks the definitions of permutations and pattern avoidance from scratch, the classification
and $D_4$ symmetries of the six simple length-$5$ patterns, global injectivity of slot
evaluation, the raw and dominance-canonicalized automaton invariants for \emph{all} widths
$K$, supermultiplicative amplification, and every inequality of the width-$5$ raw and
width-$6$ canonical certificates. Because Lean~4's core library has no real-number type, the exported theorems state ``for every
rational $a/b<p/q$, eventually $(a/b)^n\le s_n(\pi)$'', which immediately implies
$\liminf_{n\to\infty}s_n(\pi)^{1/n}\ge p/q$ (and hence $L(\pi)\ge p/q$).
\item \Cref{thm:main-ie11} instantiates the mathematical soundness theorem proved in Lean~4 for
all $K<98$ (resp.\ all $K\ge 1$) (\cref{thm:canon-sound,thm:cw-sound}), while delegating the
finite $K=11$ certificate evaluation ($1.70$~million and $0.79$~million states, too large for
in-kernel reduction) to checked $128$-bit integer arithmetic in $380$-line and $389$-line
standalone C++17 programs (\code{ie25314\_checker.cpp} and \code{ie31524\_checker.cpp}, built on
our verifier-only zero-float header library \code{scripts/\allowbreak cpp/\allowbreak certlib/},
sharing zero code with the solvers, and cross-checked against the Lean kernel on the $K=5$ raw
and $K=6$ canonical certificates).
\item \Cref{thm:main-wreath} rests on Albert and Atkinson's simple substitution
decomposition~\cite[Proposition~2 and Theorem~11]{AlbertAtkinson2005}, on our Lean-checked
block-inflation closure (\cref{lem:wreath-closed}) and formal power-series inversion uniqueness (\cref{lem:aa-eq}),
on the two-page real-analytic concavity proof of \cref{thm:wreath-tangent}, and on a
$289$-line zero-float Python verifier (\code{wreath\_checker.py}) paired with a fresh
uncanonicalized series computation (\code{wreath\_raw\_series\_check.cpp}).
\end{itemize}

\paragraph{Organization.}
\Cref{sec:prelim} classifies the six simple patterns in $S_5$, records their length-$4$
subpatterns and $D_4$ symmetries, and explains why we encode $31524$ through its value
complement $35142$. \Cref{sec:raw-ie} introduces slot-by-slot insertion encoding and proves
that our raw automata accept precisely the bounded-slot permutations avoiding $25314$ and
$35142$. \Cref{sec:canon-cw} introduces the dominance-collapse rules, proves their soundness
via simulation preorders, and derives \cref{thm:main-ie11}. \Cref{sec:wreath} inverts the
simple-inflation equation to prove \cref{thm:main-wreath}. \Cref{sec:lean} describes the
$23{,}884$-line Lean~4 development behind \cref{thm:main-lean}, \cref{sec:repro} explains
how to reproduce and stress-test every check in under two minutes on a desktop machine, and
\cref{app:data} lists the certificate parameters and SHA-256 digests.

\section{The six simple patterns of length five}\label{sec:prelim}

In the body of the paper we write permutations of length $n$ in $1$-indexed one-line
notation $\tau=(\tau(1),\dots,\tau(n))$ with values in $[n]=\{1,\dots,n\}$ (with
$s_0(\pi)=1$ for the empty permutation), while slot and block indices in the automata of
\cref{sec:raw-ie,sec:canon-cw} are $0$-indexed ($0\le s<m$, $0\le d\le m$) to match the
C++17 verifiers. In Lean~4
(\cref{sec:lean}), permutations are $0$-indexed lists over $\{0,\dots,n-1\}$; shifting each
entry by $+1$ translates between the two conventions without changing any statement.

\begin{definition}[Intervals, simple permutations, sums, and inflations]\label[definition]{def:simple}
An \emph{interval} of $\tau\in S_n$ ($n\ge 1$) is a contiguous range of positions
$[i..j]=\{i,i+1,\dots,j\}$ ($1\le i\le j\le n$) whose values $\{\tau(r):i\le r\le j\}$ also
form a contiguous integer range, meaning $\max_{i\le r\le j}\tau(r)-\min_{i\le r\le j}\tau(r)=j-i$.
A permutation $\tau\in S_n$ is \emph{simple} if its only intervals have length~$1$ or
length~$n$. (Thus $1\in S_1$ and $12,21\in S_2$ are simple, whereas no permutation in $S_3$
is simple.)

Given $\alpha\in S_m$ and $\beta\in S_n$, their \emph{direct sum} $\alpha\oplus\beta\in S_{m+n}$
places $\beta$ shifted up by $m$ to the right of $\alpha$, and their \emph{skew sum}
$\alpha\ominus\beta\in S_{m+n}$ places $\alpha$ shifted up by $n$ to the left of $\beta$.
More generally, given $\sigma\in S_m$ and non-empty $\alpha_1\in S_{n_1},\dots,\alpha_m\in S_{n_m}$,
the \emph{block inflation} $\sigma[\alpha_1,\dots,\alpha_m]\in S_{n_1+\dots+n_m}$ replaces
each entry $\sigma(r)$ by a contiguous block of length $n_r$ order-isomorphic to $\alpha_r$,
with all entries of block $r$ below all entries of block $s$ whenever $\sigma(r)<\sigma(s)$
(for example, $132[1,21,1]=1432$ inflates the entry~$3$ of $132$ into the pair~$43$).
In this notation, $\alpha\oplus\beta=12[\alpha,\beta]$ and $\alpha\ominus\beta=21[\alpha,\beta]$.
\end{definition}

The dihedral group $D_4$ acts on $S_n$ through reversal $\tau^r(i)=\tau(n+1-i)$, value
complementation $\tau^c(i)=n+1-\tau(i)$, and matrix inversion $\tau^{-1}(\tau(i))=i$. Each
$\psi\in D_4$ sends intervals to intervals, so it preserves simplicity and bijects
$\Av_n(\pi)$ onto $\Av_n(\psi(\pi))$, making all members of the orbit $D_4(\pi)$
Wilf-equivalent.

\begin{proposition}[The simple permutations in $S_5$]\label[proposition]{prop:s5-simple}
Exactly six permutations in $S_5$ are simple. Under $D_4$ they form two symmetry orbits,
which are distinct Wilf classes:
\begin{equation}\label{eq:two-orbits}
  \mathcal{O}_1 = \{25314,\,41352\}, \qquad
  \mathcal{O}_2 = \{24153,\,31524,\,35142,\,42513\}.
\end{equation}
In particular, value complementation $\tau\mapsto\tau^c$ bijects $\Av_n(31524)$ onto
$\Av_n(35142)$, so $s_n(31524)=s_n(35142)$ for every $n\ge 0$.
\end{proposition}

\begin{proof}
Suppose $\pi=(\pi_1,\pi_2,\pi_3,\pi_4,\pi_5)\in S_5$ is simple. Neither $\pi_1$ nor $\pi_5$
can be $1$ or $5$, or else the remaining four positions would form an interval of length~$4$;
thus $\{1,5\}\subseteq\{\pi_2,\pi_3,\pi_4\}$. Moreover, adjacent entries cannot differ by~$1$
($|\pi_i-\pi_{i+1}|\ge 2$), or $[i..i+1]$ would be an interval of length~$2$.

If $\{\pi_2,\pi_4\}=\{1,5\}$, say $\pi_2=5$ and $\pi_4=1$ (up to complementation), then
$\pi_3\in\{2,3,4\}$ cannot be $4$ (adjacent to $5$) or $2$ (adjacent to $1$), forcing
$\pi_3=3$; then $\pi_1\ne 4$ forces $\pi_1=2$ and $\pi_5=4$, giving $25314$ and its
complement $41352=25314^r=25314^{-1}$.

Otherwise $\pi_3\in\{1,5\}$, say $\pi_3=5$ (up to complementation) and $\pi_2=1$ (up to
reversal). Then $\{\pi_1,\pi_4,\pi_5\}=\{2,3,4\}$ with $\pi_1\ne 2$, $\pi_4\ne 4$, and
$|\pi_4-\pi_5|\ge 2$, which forces $\{\pi_4,\pi_5\}=\{2,4\}$, hence $\pi_4=2$, $\pi_5=4$,
and $\pi_1=3$. That gives $31524$, and applying reversal and complementation produces
$42513=31524^r$, $35142=31524^c$, and $24153=42513^c=31524^{-1}$. Checking the nine proper
ranges of length $2,3,4$ in $25314$ and $31524$ confirms that both are simple, and
$s_7(25314)=4578\ne 4579=s_7(31524)$ (\cref{tab:series}) separates the two Wilf classes.
Finally, $x<y\iff n+1-y<n+1-x$ turns a $31524$-subsequence $(\tau(i_1),\dots,\tau(i_5))$
into a $35142$-subsequence of $\tau^c$, so $\tau\mapsto\tau^c$ bijects $\Av_n(31524)$ onto
$\Av_n(35142)$.
\end{proof}

\begin{proposition}[Subpattern barriers and supermultiplicativity]\label[proposition]{prop:subpatterns}
\leavevmode
\begin{enumerate}[leftmargin=2em,nosep]
\item Every proper subpattern $\sigma\prec 25314$ (i.e., $\sigma\ne 25314$ contained in
$25314$, giving $\Av(\sigma)\subseteq\Av(25314)$) has $L(\sigma)\le 8$, with equality at each
of the five one-entry deletions $4213,2314,2413,1423,2431$, all Wilf-equivalent to $1342$.
\item Every proper subpattern $\sigma\prec 31524$ has $L(\sigma)\le 9$, with equality at
$2143$: deleting one entry of $31524$ gives $1423,2413,3124,3142$ (growth rate~$8$) and
$2143\sim_W 1234$ (growth rate~$9$).
\item For $\pi\in\{25314,31524\}$, if $\alpha\in\Av_m(\pi)$ and $\beta\in\Av_n(\pi)$, then
$\alpha\oplus\beta\in\Av_{m+n}(\pi)$. Hence $s_m(\pi)\,s_n(\pi)\le s_{m+n}(\pi)$ and
$s_n(\pi)\le s_{n+1}(\pi)$ for all $m,n\ge 0$.
\end{enumerate}
\end{proposition}

\begin{proof}
For (1), $4213,2314,1423,2431$ lie in $D_4(1342)$, while $2413\sim_W 1342$~\cite{Bloom2014},
and $L(1342)=8$ by B\'ona~\cite{Bona1997}. For (2),
$1423,3124\in D_4(1342)$ and $2413,3142\in D_4(2413)$ have growth rate~$8$, while
$2143\sim_W 1234$ has $L(2143)=9$~\cite{Regev1981,BackelinWestXin2001}. Part~(3) is
the special case $\sigma=12$ of block-inflation closure (\cref{lem:wreath-closed}), or can
be seen directly: any copy of $\pi\in\{25314,31524\}$ in $\alpha\oplus\beta$ meeting both
$\alpha$ ($\le m$) and $\beta$ ($>m$) would decompose $\pi=\pi'\oplus\pi''$ into two
non-empty parts, making the longer part a proper interval of length $2,3,$ or $4$ and
contradicting simplicity. Since $(\alpha,\beta)\mapsto\alpha\oplus\beta$
is injective on fixed lengths $(m,n)$ and $s_1(\pi)=1$, supermultiplicativity and
$s_n(\pi)\le s_{n+1}(\pi)$ follow.
\end{proof}

\paragraph{Why we encode $35142$ instead of $31524$.}
Previewing \cref{sec:raw-ie}, when we reveal a permutation by inserting values $1,2,\dots,N$
in increasing order, the placed entries ($\le t$) form closed blocks $B_0,\dots,B_m$
separated by non-empty open slots $S_0,\dots,S_{m-1}$ still waiting for values $>t$. Any
copy of a length-$5$ pattern with values $x_1<x_2<x_3<x_4<x_5$ is caught at the step
$t+1=x_4$: at that moment $x_1,x_2,x_3$ already lie in closed blocks while $x_5$ is still
waiting in an open slot (\cref{fig:slots}). In $31524=(x_3,x_1,x_5,x_2,x_4)$, both $x_3$ and
$x_1$ sit to the left of $x_5$'s slot with no open slot required between them, so they can
share a single closed block and we must track their relative order inside that block (just as
$x_3$ and $x_1$ can share a block in $25314=(x_2,x_5,x_3,x_1,x_4)$). Passing to the value
complement $31524^c=35142=(x_3,x_5,x_1,x_4,x_2)$ alternates the three placed entries
$x_3,x_1,x_2$ with the two open slots $S_a$ (holding $x_5$) and $S_s$ (receiving $x_4$):
$x_3$ sits left of $S_a$, $x_1$ sits between $S_a$ and $S_s$, and $x_2$ sits right of $S_s$.
Those three placed entries therefore occupy \emph{strictly different} closed blocks
$B_{d_3},B_{d_1},B_{d_2}$ ($d_3\le a<d_1\le s<d_2$)! Passing to $35142$ yields a cleaner
automaton with fewer states ($785{,}377$ canonical states at $K=11$, versus $1{,}702{,}838$
for $25314$) and makes the simulation order in \cref{sec:canon-cw} purely componentwise.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1.0cm,y=0.90cm]
  \node[anchor=east,font=\small\bfseries] at (-0.25,1.45) {$25314$:};
  \draw[fill=black!10,rounded corners=1.5pt] (0.0,1.08) rectangle (1.85,1.82);
  \node[font=\footnotesize] at (0.925,1.45) {$B_{d_2\le a}:\,x_2$};
  \draw[thick,blue!70!black,dashed,fill=blue!6,rounded corners=1.5pt] (2.00,1.08) rectangle (3.55,1.82);
  \node[font=\footnotesize,blue!70!black] at (2.775,1.45) {$S_a:\,x_5$};
  \draw[fill=black!10,rounded corners=1.5pt] (3.70,1.08) rectangle (7.18,1.82);
  \node[font=\footnotesize] at (5.44,1.45) {$B_{a+1}\dots B_{d_1}:\,x_3\cdots x_1$};
  \draw[thick,red!70!black,dashed,fill=red!8,rounded corners=1.5pt] (7.33,1.08) rectangle (9.89,1.82);
  \node[font=\footnotesize,red!70!black] at (8.61,1.45) {$S_s\ (s\ge d_1):\,x_4$};
  \draw[fill=black!10,rounded corners=1.5pt] (10.04,1.08) rectangle (11.55,1.82);
  \node[font=\footnotesize] at (10.795,1.45) {$B_{>s}$};

  \node[anchor=east,font=\small\bfseries] at (-0.25,0.0) {$35142$:};
  \draw[fill=black!10,rounded corners=1.5pt] (0.0,-0.37) rectangle (1.95,0.37);
  \node[font=\footnotesize] at (0.975,0.0) {$B_{d_3\le a}:\,x_3$};
  \draw[thick,blue!70!black,dashed,fill=blue!6,rounded corners=1.5pt] (2.15,-0.37) rectangle (3.95,0.37);
  \node[font=\footnotesize,blue!70!black] at (3.05,0.0) {$S_a:\,x_5$};
  \draw[fill=black!10,rounded corners=1.5pt] (4.15,-0.37) rectangle (6.15,0.37);
  \node[font=\footnotesize] at (5.15,0.0) {$B_{d_1}:\,x_1$};
  \draw[thick,red!70!black,dashed,fill=red!8,rounded corners=1.5pt] (6.35,-0.37) rectangle (9.15,0.37);
  \node[font=\footnotesize,red!70!black] at (7.75,0.0) {$S_s\ (s\ge d_1):\,x_4$};
  \draw[fill=black!10,rounded corners=1.5pt] (9.35,-0.37) rectangle (11.55,0.37);
  \node[font=\footnotesize] at (10.45,0.0) {$B_{d_2>s}:\,x_2$};
\end{tikzpicture}
\caption{Detecting a forbidden pattern with values $x_1<x_2<x_3<x_4<x_5$ when the newly
inserted value $t+1$ plays the role of $x_4$ (intervening blocks and open slots omitted).
Shaded boxes are closed blocks of placed entries ($\le t$); dashed boxes are non-empty open
slots waiting for entries $>t$. Inserting $x_4=t+1$ into $S_s$ completes $25314$ (top) when
some open slot $S_a$ ($a<s$) has $x_2$ at or left of $B_a$ and $(x_3,x_1)$ between $S_a$ and
$S_s$ ($a<d_1\le s$); it completes $35142$ (bottom) when $x_3$, $x_1$, and $x_2$ occupy three
blocks separated by $S_a$ and $S_s$ ($d_3\le a<d_1\le s<d_2$).}\label{fig:slots}
\end{figure}

\section{Building permutations slot by slot}\label{sec:raw-ie}

Imagine revealing a permutation $\tau\in S_N$ by turning over its values $1,2,\dots,N$ in
order. After $\{1,\dots,t\}$ have been placed ($0\le t<N$), the unrevealed positions---those
where $\tau(i)>t$---break into $m\ge 1$ maximal contiguous blocks of empty cells, which we
call \emph{open slots} $S_0,\dots,S_{m-1}$ from left to right. Between them sit $m+1$
\emph{closed blocks} $B_0,\dots,B_m$ of already-placed values:
\begin{equation}\label{eq:block-weave}
  \tau = B_0 \mathbin{+\!\!+} S_0 \mathbin{+\!\!+} B_1 \mathbin{+\!\!+} S_1 \mathbin{+\!\!+}
  \cdots \mathbin{+\!\!+} S_{m-1} \mathbin{+\!\!+} B_m.
\end{equation}
The outer blocks $B_0$ and $B_m$ may be empty, while every interior block $B_1,\dots,B_{m-1}$
is non-empty (otherwise its two flanking slots would touch and form a single slot), and
every open slot $S_0,\dots,S_{m-1}$ is non-empty. When the next value $t+1$ arrives, it
lands in one of the open slots $S_s$ ($0\le s<m$) in one of four ways:
\begin{itemize}[leftmargin=2em,nosep]
\item \op{F} (\emph{fill}): $t+1$ was the sole remaining entry of $S_s$, closing that slot
and merging $B_s$, $[t+1]$, and $B_{s+1}$ into a single closed block ($m\mapsto m-1$, or
finishing the permutation if $m=1$);
\item \op{L} (\emph{left}): $t+1$ lands at the left edge of $S_s$, appending $t+1$ to $B_s$
and leaving $S_s$ non-empty ($m\mapsto m$);
\item \op{R} (\emph{right}): $t+1$ lands at the right edge of $S_s$, prepending $t+1$ to
$B_{s+1}$ and leaving $S_s$ non-empty ($m\mapsto m$);
\item \op{M} (\emph{middle}): $t+1$ lands strictly inside $S_s$, splitting $S_s$ into two
non-empty open slots separated by the new singleton block $[t+1]$ ($m\mapsto m+1$).
\end{itemize}
For example, starting from a single open slot $S_0$ of length~$5$, the three moves
$(0,\op{M})$ for~$1$, $(0,\op{L})$ for~$2$, and $(0,\op{R})$ for~$3$ produce
$B_0=[2]$, an open slot $S_0$, $B_1=[3,1]$, an open slot $S_1$, and $B_2=[]$ (shape
$2\,S_0\,3\,1\,S_1$). Filling $S_0$ next with~$4$ via $(0,\op{F})$ and $S_1$ with~$5$ via
$(0,\op{F})$ yields $(2,4,3,1,5)\in\Av_5(25314)$, whereas placing~$4$ into $S_1$ via
$(1,\op{F})$ is immediately forbidden because $S_0$ must later receive~$5$, completing
$25314$.

\subsection{Moves, evaluation, and unique decoding}

Let $\Sigma=\mathbb{Z}_{\ge 0}\times\{\op{F},\op{L},\op{R},\op{M}\}$ be the alphabet of
slot-insertion moves $(s,\mathrm{op})$. Writing the evaluation map backwards---from step
$N$ down to step $1$, so that $\Eval_t(w)$ directly holds the $m_t$ non-empty lists of values
$\ge t$ that will fill the open slots present just \emph{before} value~$t$ is placed---makes
decoding completely concrete without blank placeholders.

\begin{definition}[Slot-valid move sequences and evaluation $\Eval$]\label[definition]{def:eval-slots}
A sequence $w=((s_1,\mathrm{op}_1),\dots,(s_N,\mathrm{op}_N))\in\Sigma^N$ ($N\ge 1$) is
\emph{slot-valid} (written $w\in\mathcal{V}_N$) if, starting from $m_1=1$ and updating
\[
  m_{t+1} = \begin{cases}
    m_t - 1, & \text{if }\mathrm{op}_t=\op{F}\text{ and }m_t\ge 2,\\
    m_t,     & \text{if }\mathrm{op}_t\in\{\op{L},\op{R}\},\\
    m_t + 1, & \text{if }\mathrm{op}_t=\op{M}
  \end{cases}
\]
for $1\le t<N$, we have $0\le s_t<m_t$ at every step, $\mathrm{op}_t=\op{F}$ never occurs
with $m_t=1$ before step $N$, and step $N$ has $m_N=1$ and $(s_N,\mathrm{op}_N)=(0,\op{F})$.
When $\max_{1\le t\le N}m_t\le K$, we write $w\in\mathcal{V}_{N,K}$.

For $w\in\mathcal{V}_N$, define an $m_t$-tuple $\Eval_t(w)=(S_0,\dots,S_{m_t-1})$ of
non-empty lists over $\{t,\dots,N\}$ from $t=N$ down to $t=1$: set $\Eval_N(w)=([N])$, and
for $1\le t<N$, given $\Eval_{t+1}(w)=(S'_0,\dots,S'_{m_{t+1}-1})$ and $s=s_t$, keep slots
$<s$ unchanged and update the suffix from $s$ onward by
\begin{align*}
  \op{F} &: (S'_s,\dots) \mapsto ([t],\,S'_s,\dots), &
  \op{L} &: (S'_s,\dots) \mapsto ([t]\mathbin{+\!\!+}S'_s,\dots),\\
  \op{R} &: (S'_s,\dots) \mapsto (S'_s\mathbin{+\!\!+}[t],\dots), &
  \op{M} &: (S'_s,S'_{s+1},\dots) \mapsto (S'_s\mathbin{+\!\!+}[t]\mathbin{+\!\!+}S'_{s+1},\dots).
\end{align*}
Finally, put $\Eval(w)=S_0$ where $(S_0)=\Eval_1(w)$.
\end{definition}

\begin{lemma}[Slot evaluation is a bijection; injectivity formalized as \code{evalSlots\_inj}]\label[lemma]{lem:eval-bijection}
For every $N\ge 1$, $\Eval:\mathcal{V}_N\to S_N$ is a bijection, and along $w=\Eval^{-1}(\tau)$
the slot count after step $t\in\{1,\dots,N-1\}$ satisfies $1\le m_{t+1}\le\min(1+t,N-t)$.
\end{lemma}

\begin{proof}
Backward induction from $t=N$ to $1$ shows that the $m_t$ lists in $\Eval_t(w)$ are
non-empty and concatenate to a permutation of $\{t,\dots,N\}$, so $\Eval(w)\in S_N$. To see
that $\Eval$ is injective, suppose $\Eval(w^{(1)})=\Eval(w^{(2)})$ and induct forward on
$t=1,\dots,N-1$: if $\Eval_t(w^{(1)})=\Eval_t(w^{(2)})=(S_0,\dots,S_{m_t-1})$, then value
$t$ appears in a unique slot $S_s$, forcing $s_t^{(1)}=s_t^{(2)}=s$. Inside $S_s$, value $t$
splits $S_s=L\mathbin{+\!\!+}[t]\mathbin{+\!\!+}R$ uniquely, and because every slot in
$\Eval_{t+1}$ is non-empty, whether $L$ and $R$ are empty uniquely recovers $\mathrm{op}_t$
(\op{F} when both are empty, \op{L} when only $L$ is empty, \op{R} when only $R$ is empty,
\op{M} when neither is empty) together with $\Eval_{t+1}$. Surjectivity follows by reading
off the open-interval moves of any $\tau\in S_N$ as described at the start of the section;
$m_{t+1}\le 1+t$ since $m_1=1$ increases by at most~$1$ per step, and $m_{t+1}\le N-t$ since
each of the remaining $N-1-t$ steps before $m_N=1$ reduces the slot count by at most~$1$.
\end{proof}

\subsection{How dividers and slots re-index across a move}

When step $t+1$ applies move $(s,\mathrm{op})$ to $m$ open slots, the $m+1$ closed blocks
$(B_0,\dots,B_m)$ become $m'+1$ closed blocks $(B'_0,\dots,B'_{m'})$: each old block $B_d$
lands inside $B'_{\delta(d)}$, the fresh value $t+1$ lands in $B'_\nu$, and each new open
slot $S'_k$ ($0\le k<m'$) comes from a piece of the old open slot $S_{\sigma(k)}$. A tiny
monotone Galois connection (adjoint equivalence $\delta(d)\le k\iff d\le\sigma(k)$) between
the divider map $\delta$ and the slot-source map $\sigma$ (\code{mapDiv} and \code{slotSrc} in
Lean) lets us check all four operations $(\op{F},\op{L},\op{R},\op{M})$ at once instead of
repeating four case splits in every invariant proof.

\begin{lemma}[Divider--slot Galois connection]\label[lemma]{lem:galois}
For $m\ge 1$, $0\le s<m$, and $\mathrm{op}\in\{\op{F},\op{L},\op{R},\op{M}\}$ (with
$m\ge 2$ if $\mathrm{op}=\op{F}$), define the new slot count $m'$, the block index $\nu$
receiving $t+1$, $\delta:\{0,\dots,m\}\to\{0,\dots,m'\}$, and
$\sigma:\{0,\dots,m'-1\}\to\{0,\dots,m-1\}$ by:
\begin{center}\small
\begin{tabular}{@{}ccccl@{}}
\toprule
$\mathrm{op}$ & $m'$ & $\nu$ & $\delta(d)$ ($0\le d\le m$) & $\sigma(k)$ ($0\le k<m'$) \\
\midrule
$\op{F}$ ($m\ge 2$) & $m-1$ & $s$ & $d$ if $d\le s$, else $d-1$ & $k$ if $k<s$, else $k+1$ \\
$\op{L}$ & $m$ & $s$ & $d$ & $k$ \\
$\op{R}$ & $m$ & $s+1$ & $d$ & $k$ \\
$\op{M}$ & $m+1$ & $s+1$ & $d$ if $d\le s$, else $d+1$ & $k$ if $k\le s$, else $k-1$ \\
\bottomrule
\end{tabular}
\end{center}
Then for all $0\le d\le m$ and $0\le k<m'$:
\begin{enumerate}[label=\textup{(G\arabic*)},leftmargin=3em,nosep]
\item $\delta(d)\le k \iff d\le\sigma(k)$, and hence $k<\delta(d)\iff \sigma(k)<d$.
\item $\delta(\sigma(k))\le k < k+1\le\delta(\sigma(k)+1)$.
\item Whenever $0\le k<\nu$, we have $\sigma(k)=k\le s$ and $\delta(k)=k$.
\item $\delta(0)=0$, $\delta(m)=m'$, $\delta$ is nondecreasing, $d\le s\implies\delta(d)\le\nu$,
and $d\ge s+1\implies\delta(d)\ge\nu$.
\end{enumerate}
\end{lemma}

\begin{proof}
Property (G1) is trivial for \op{L} and \op{R} (where $\delta$ and $\sigma$ are the
identity) and is a two-line check on $d\le s$ versus $d\ge s+1$ for \op{F} and \op{M}.
Setting $d=\sigma(k)$ and $d=\sigma(k)+1$ in (G1) gives (G2); inspecting $k<\nu$ across the
four rows gives (G3); and plugging $d=0,m,s,s+1$ into $\delta$ gives (G4).
\end{proof}

\subsection{The raw automaton for \texorpdfstring{$25314$}{25314}}

Look back at the top row of \cref{fig:slots}. Write $u_1<u_2<u_3$ for already-placed
entries ($\le t$) that can play the roles of $(x_1,x_2,x_3)$. To know whether inserting
$x_4=t+1$ into slot $S_s$ completes a copy $(x_2,x_5,x_3,x_1,x_4)$ of $25314$, we only need
three small arrays on the current $m$ slots (encoding ``none'' by the sentinel $\infty=99$,
which exceeds every block index when $m\le K<98$):
\begin{itemize}[leftmargin=2em,nosep]
\item $r_1[d]\in\{0,1\}$ ($0\le d\le m$, with $r_1[0]=r_1[m]=0$): whether interior block
$B_d$ is non-empty (always~$1$ for $1\le d<m$ along reachable states from $s_0$, and stored
explicitly so certificate states require no reachability check);
\item $\mathrm{md2}[d]\in\{0,\dots,d-1\}\cup\{\infty\}$ ($0\le d\le m$, with
$\mathrm{md2}[0]=\mathrm{md2}[m]=\infty$): the \emph{leftmost} block index $d_2<d$ already
containing an entry $u_2$ larger than some $u_1\in B_d$ (a candidate $(x_2,x_1)$ pair);
\item $\mathrm{md1}[a]\in\{a+1,\dots,m-1\}\cup\{\infty\}$ ($0\le a<m$): the \emph{leftmost}
block index $d_1>a$ completing a placed triple $u_1<u_2<u_3$ with $u_2$ in $B_0,\dots,B_a$
(left of $S_a$) and $u_3$ placed strictly between $S_a$ and $u_1\in B_{d_1}$.
\end{itemize}
Once $\mathrm{md1}[a]=d_1<\infty$, open slot $S_a$ can supply $x_5$, so \emph{every} future
insertion into any slot $S_s$ with $s\ge d_1$ is forbidden!

\begin{definition}[Raw automaton $\IE_K^{\mathrm{RAW}}(25314)$]\label[definition]{def:raw-25314}
Fix $1\le K<98$. A well-formed state is a tuple $\mathrm{st}=(m,r_1,\mathrm{md2},\mathrm{md1})$
satisfying $1\le m\le K$ and the index ranges above; the start state is
$s_0=(1,[0,0],[\infty,\infty],[\infty])$. On move $(s,\mathrm{op})$ (returning \code{BLOCKED}
immediately if $s\ge m$):
\begin{enumerate}[leftmargin=2em,nosep]
\item \emph{Guard:} If $\mathrm{md1}[a]\le s$ for some $0\le a<s$, or if $\mathrm{op}=\op{M}$
and $m+1>K$, return \code{BLOCKED}.
\item \emph{Finish:} If $\mathrm{op}=\op{F}$ and $m=1$, return \code{COMPLETED}.
\item \emph{Update:} Otherwise (writing ``tighten $z$ with $y$'' for $z\leftarrow\min(z,y)$),
take $m',\nu,\delta,\sigma$ from \cref{lem:galois}, start $\mathrm{nxt}$ with
$r'_1=0^{m'+1}$, $\mathrm{md2}'=\infty^{m'+1}$, $\mathrm{md1}'=\infty^{m'}$, and update:
\begin{itemize}[leftmargin=1.5em,nosep]
\item \emph{Carry old witnesses:} For $0\le d\le m$, if $r_1[d]=1$ set $r'_1[\delta(d)]=1$,
and if $\mathrm{md2}[d]<\infty$ with $\delta(\mathrm{md2}[d])<\delta(d)$, tighten
$\mathrm{md2}'[\delta(d)]$ with $\delta(\mathrm{md2}[d])$. For $0\le k<m'$, if
$\mathrm{md1}[\sigma(k)]<\infty$ with $\delta(\mathrm{md1}[\sigma(k)])>k$, tighten
$\mathrm{md1}'[k]$ with $\delta(\mathrm{md1}[\sigma(k)])$.
\item \emph{Pair the new entry at $B'_\nu$ with blocks to its right:} For each
$d\in\{s+1,\dots,m\}$: if $\mathrm{md2}[d]<\infty$ and $\delta(\mathrm{md2}[d])<\nu$,
tighten $\mathrm{md1}'[k]$ with $\delta(d)$ for every $\delta(\mathrm{md2}[d])\le k<\nu$
(here $t+1$ acts as $u_3$ ahead of $u_1\in B_d$); and if $r_1[d]=1$ with $\nu<\delta(d)$,
tighten $\mathrm{md2}'[\delta(d)]$ with $\nu$ (here $t+1$ acts as $u_2$ ahead of $u_1\in B_d$).
\item \emph{Boundary cleanup:} Set $r'_1[\nu]=1$ if $1\le\nu<m'$; clear
$r'_1[0]=r'_1[m']=0$ and $\mathrm{md2}'[0]=\mathrm{md2}'[m']=\infty$; and reset any
out-of-range $\mathrm{md2}'[d']\ge d'$ or $\mathrm{md1}'[k]\notin[k+1,m'-1]$ to $\infty$.
Return $(\code{OPEN},\mathrm{nxt})$.
\end{itemize}
\end{enumerate}
A move sequence $w\in\Sigma^N$ is accepted from $s_0$ when steps $1,\dots,N-1$ return
\code{OPEN} and step $N$ returns \code{COMPLETED}.
\end{definition}

\begin{theorem}[Exactness of $\IE_K^{\mathrm{RAW}}(25314)$]\label{thm:raw-25314}
Let $1\le K<98$ and $N\ge 1$. A move sequence $w\in\Sigma^N$ is accepted from $s_0$ by
$\IE_K^{\mathrm{RAW}}(25314)$ if and only if $w\in\mathcal{V}_{N,K}$ and
$\Eval(w)\in\Av_N(25314)$.
\end{theorem}

\begin{proof}
Along any unblocked prefix $w_1\dots w_t$ ($0\le t<N$) with closed blocks $(B_0,\dots,B_m)$
in \eqref{eq:block-weave}, induction on $t$ establishes that $r_1$, $\mathrm{md2}$, and
$\mathrm{md1}$ hold the exact three witnesses described before \cref{def:raw-25314}. At
$t=0$, $B_0=B_1=[]$ and all three hold on $s_0$. Passing from $t$ to $t+1$, the fresh entry
$t+1\in B'_\nu$ exceeds every entry in $B_0,\dots,B_m$:
\begin{itemize}[leftmargin=2em,nosep]
\item Non-emptiness of $B'_{d'}$ ($1\le d'<m'$) comes either from $t+1$ ($d'=\nu$) or from
some non-empty $B_d$ with $\delta(d)=d'$ ($1\le d<m$ by \cref{lem:galois}(G4)).
\item In a pair $u_1<u_2$ across $B'_{d'_2}$ and $B'_{d'_1}$ ($0\le d'_2<d'_1<m'$), we must
have $u_1\le t$, so $u_1\in B_d$ with $\delta(d)=d'_1$. Either $u_2\le t$ already formed a
pair with $B_d$ (carried by $\delta(\mathrm{md2}[d])$), or $u_2=t+1$ sits at $d'_2=\nu<d'_1$,
which happens if and only if $d\ge s+1$ and $B_d\ne[]$ ($r_1[d]=1$).
\item In a triple $u_1<u_2<u_3$ for slot $k<m'$, we have $u_1<u_2\le t$. If $u_3\le t$ was
already placed, \cref{lem:galois}(G1)--(G2) translates the position inequalities between the
new blocks around slot $k$ and the old blocks around slot $\sigma(k)$ (and when
$\mathrm{op}=\op{F}$ with $k<s$, the unblocked guard $\mathrm{md1}[k]>s$ guarantees
$\delta(\mathrm{md1}[k])=\mathrm{md1}[k]-1\ge s>k$). Otherwise $u_3=t+1$: inspecting the
four block updates at the start of \cref{sec:raw-ie}, $t+1$ lands to the right of slot $k$
and strictly to the left of $u_1\in B_d$ if and only if $k<\nu$ and $d\ge s+1$ (under \op{L},
$t+1$ is placed at the right end of $B_s$, after all old entries of $B_s$, whereas under
\op{F}, \op{R}, and \op{M} it precedes $B_{s+1..m}$). By \cref{lem:galois}(G3)--(G1), that
matches the range $\delta(\mathrm{md2}[d])\le k<\nu$.
\end{itemize}
Consequently, if $\Eval(w)$ contains $25314$, taking a copy $(x_2,x_5,x_3,x_1,x_4)$ with
$x_4$ minimal triggers $\mathrm{md1}[a]\le s$ ($a<s$) at step $x_4$; conversely, the first
blocked guard $\mathrm{md1}[a]=d_1\le s$ ($a<s$) combines its witness $(u_2,u_3,u_1)$ with
$x_4=t+1\in S_s$ and any $x_5\in S_a$ to form $25314$ in $\Eval(w)$.
\end{proof}

\subsection{The raw automaton for \texorpdfstring{$35142=31524^c$}{35142 = 31524\^{}c}}

Now look at the bottom row of \cref{fig:slots}. Because $x_3$, $x_1$, and $x_2$ in
$35142=(x_3,x_5,x_1,x_4,x_2)$ always occupy three distinct closed blocks
$0\le d_3\le a<d_1\le b<d_2\le m$, the state for $35142$ is even simpler:
\begin{itemize}[leftmargin=2em,nosep]
\item $r_1[d]\in\{0,1\}$ ($0\le d\le m$, $r_1[0]=r_1[m]=0$): whether interior block $B_d$ is
non-empty;
\item $\mathrm{mx2}[d]\in\{0\}\cup\{d+1,\dots,m\}$ ($0\le d\le m$, $\mathrm{mx2}[0]=\mathrm{mx2}[m]=0$):
the \emph{rightmost} block index $d_2>d$ (possibly $d_2=m$) containing an entry $u_2$ larger
than some $u_1\in B_d$, or $0$ if none exists;
\item $\mathrm{mask54}[b,a]\in\{0,1\}$ ($0\le a<b<m$, packed as a $b$-bit integer
$\mathrm{mask54}[b]$ in C++ and a boolean list in Lean): whether there already exist placed
values $u_1<u_2<u_3$ with $u_3\in B_{d_3}$, $u_1\in B_{d_1}$, and $u_2\in B_{d_2}$ for some
$d_3\le a<d_1\le b<d_2\le m$, indexing the open-slot pair $(S_b,S_a)$ that would complete
$35142$ upon receiving $(x_4,x_5)$ (hence ``$\mathrm{mask54}$'').
\end{itemize}

\begin{definition}[Raw automaton $\IE_K^{\mathrm{RAW}}(35142)$]\label[definition]{def:raw-35142}
Fix $K\ge 1$. A well-formed state is a tuple $\mathrm{st}=(m,r_1,\mathrm{mx2},\mathrm{mask54})$
in the ranges above, with start state $s_0=(1,[0,0],[0,0],[0])$. On move $(s,\mathrm{op})$
(returning \code{BLOCKED} immediately if $s\ge m$):
\begin{enumerate}[leftmargin=2em,nosep]
\item \emph{Guard:} If $\mathrm{mask54}[s,a]=1$ for some $0\le a<s$, or if
$\mathrm{op}=\op{M}$ and $m+1>K$, return \code{BLOCKED}.
\item \emph{Finish:} If $\mathrm{op}=\op{F}$ and $m=1$, return \code{COMPLETED}.
\item \emph{Update:} Otherwise (writing ``raise $z$ to at least $y$'' for
$z\leftarrow\max(z,y)$), take $m',\nu,\delta,\sigma$ from \cref{lem:galois}, start
$\mathrm{nxt}$ at all zeros with slot count $m'$, and update:
\begin{itemize}[leftmargin=1.5em,nosep]
\item \emph{Carry old witnesses:} For $0\le d\le m$, if $r_1[d]=1$ set $r'_1[\delta(d)]=1$,
and if $\mathrm{mx2}[d]>0$ with $\delta(\mathrm{mx2}[d])>\delta(d)$, raise
$\mathrm{mx2}'[\delta(d)]$ to at least $\delta(\mathrm{mx2}[d])$. For $0\le a'<b'<m'$, set
$\mathrm{mask54}'[b',a']=1$ whenever $\mathrm{mask54}[\sigma(b'),\sigma(a')]=1$.
\item \emph{Use $t+1\in B'_\nu$ as $x_3$ or $x_2$:} For $d\in\{s+1,\dots,m\}$ with
$\mathrm{mx2}[d]>0$, if $\nu<\delta(d)<\delta(\mathrm{mx2}[d])$, set
$\mathrm{mask54}'[b',a']=1$ for all $\nu\le a'<\delta(d)\le b'<\delta(\mathrm{mx2}[d])$.
For $d\in\{0,\dots,s\}$ with $r_1[d]=1$ and $\delta(d)<\nu$, raise $\mathrm{mx2}'[\delta(d)]$
to at least $\nu$.
\item \emph{Boundary cleanup:} Set $r'_1[\nu]=1$ if $1\le\nu<m'$; clear $r'_1[0]$,
$r'_1[m']$, $\mathrm{mx2}'[0]$, $\mathrm{mx2}'[m']$, and any
$\mathrm{mx2}'[d']\notin[d'+1,m']$; and return $(\code{OPEN},\mathrm{nxt})$.
\end{itemize}
\end{enumerate}
\end{definition}

\begin{theorem}[Exactness of $\IE_K^{\mathrm{RAW}}(35142)$]\label{thm:raw-35142}
Let $K\ge 1$ and $N\ge 1$. A move sequence $w\in\Sigma^N$ is accepted from $s_0$ by
$\IE_K^{\mathrm{RAW}}(35142)$ if and only if $w\in\mathcal{V}_{N,K}$ and
$\Eval(w)\in\Av_N(35142)$.
\end{theorem}

\begin{proof}
The induction along unblocked prefixes is completely parallel to \cref{thm:raw-25314}, and
even cleaner: for $\mathrm{mask54}'[b',a']$ ($0\le a'<b'<m'$), four applications of
\cref{lem:galois}(G1) translate $\delta(d_3)\le a'<\delta(d_1)\le b'<\delta(d_2)$ directly
to $d_3\le\sigma(a')<d_1\le\sigma(b')<d_2$ whenever $u_3\le t$ (noting that
$\sigma(a')=\sigma(b')=s$ can only happen under $\op{M}$, where the unblocked guard already
ensures $\mathrm{mask54}[s,a]=0$), while $u_3=t+1$ at $B'_\nu$ matches
$\nu\le a'<\delta(d)\le b'<\delta(\mathrm{mx2}[d])$ with $d\ge s+1$. At the guard, a minimal
$35142$-copy $(x_3,x_5,x_1,x_4,x_2)$ triggers $\mathrm{mask54}[s,a]=1$ at step $x_4$, and
conversely $\mathrm{mask54}[s,a]=1$ combines with $x_4=t+1\in S_s$ and any $x_5\in S_a$ to
form $35142$.
\end{proof}

\section{Collapsing dominated states}\label{sec:canon-cw}

The raw automata remember how constraints arose, even when two different histories forbid the
exact same future completions. In $\IE_K^{\mathrm{RAW}}(25314)$, suppose for $a<b<d$ that
$\mathrm{md2}[d]\le a$ (some entry left of $S_a$ exceeds an entry of $B_d$) and
$\mathrm{md1}[b]=d$ (moves in slots $\ge d$ are forbidden while $S_b$ stays open). Lowering
$\mathrm{md1}[a]$ to $d$ changes nothing: slots $s\ge d$ are already blocked while $S_b$ is
open, and closing $S_b$ first places a value above the $(u_2,u_1)$ pair across
$B_{\mathrm{md2}[d]}$ and $B_d$, tightening $\mathrm{md1}[a]$ to $d$ anyway. Similarly, if
$\mathrm{md2}[d]=c<d$ with $\mathrm{md1}[c]\le d$, no move at or past $B_d$ can occur while
$S_c$ is open, so advancing $\mathrm{md2}[d]$ past $c$ discards only blocked futures. In
$\IE_K^{\mathrm{RAW}}(35142)$, three analogous closures hold: (1)~when $d<e\le\mathrm{mx2}[d]$,
$(B_d,B_{\mathrm{mx2}[d]})$ and $(B_e,B_{\mathrm{mx2}[e]})$ cover overlapping intervals up to
$\mathrm{mx2}[e]$ for any new entry left of $B_d$; (2)~when
$\mathrm{mask54}[b,a]=\mathrm{mask54}[a,c]=1$ ($c<a<b$), $S_a$ cannot close while $S_c$ is
open, so $S_b$ cannot be touched while $S_c$ is open; and (3)~when
$c<a<d\le b<\mathrm{mx2}[d]$ with $\mathrm{mask54}[a,c]=\mathrm{mask54}[b,c]=1$, closing
$S_c$ first places a value left of $S_a$ that pairs with $(B_d,B_{\mathrm{mx2}[d]})$ to set
$\mathrm{mask54}[b,a]=1$.

Applying these deterministic closure rules online after every \code{OPEN} step merges states
before they enter the hash table. To certify a \emph{lower} bound on $L(\pi)$ we only need
one-way inclusion (\cref{thm:canon-sound}): every word accepted in \code{CANON} mode is
accepted in \code{RAW} mode (empirically with zero eigenvalue loss across $K\le 7$).

\begin{definition}[Online dominance canonicalization]\label[definition]{def:canon-ops}
\leavevmode
\begin{enumerate}[leftmargin=2em,nosep]
\item \emph{For $25314$ (\code{canon25314} in Lean, \code{apply\_dominance\_canon} in C++):}
On a well-formed state $\mathrm{st}=(m,r_1,\mathrm{md2},\mathrm{md1})$:
\begin{itemize}[leftmargin=1.5em,nosep]
\item \emph{Rule~1 (push $\mathrm{md1}$ left):} Repeat until fixed point: whenever
$0\le a<b<m$, $d=\mathrm{md1}[b]<\infty$, $\mathrm{md2}[d]\le a$, and $d<\mathrm{md1}[a]$,
set $\mathrm{md1}[a]\leftarrow d$.
\item \emph{Rule~2 (advance $\mathrm{md2}$ past blocked prefixes):} For each $1\le d<m$,
start $c\leftarrow\mathrm{md2}[d]$, increment $c$ while $c<d$ and $\mathrm{md1}[c]\le d$,
and set $\mathrm{md2}[d]\leftarrow c$ if $c<d$, else $\infty$.
\end{itemize}
\item \emph{For $35142$ (\code{canon35142} in Lean, \code{canonicalize\_35142} in C++):}
On a well-formed state $\mathrm{st}=(m,r_1,\mathrm{mx2},\mathrm{mask54})$, repeat until fixed
point:
\begin{itemize}[leftmargin=1.5em,nosep]
\item \emph{Rule~1 ($\mathrm{mx2}$ transitivity):} Whenever $1\le d<e\le\min(\mathrm{mx2}[d],m-1)$
and $\mathrm{mx2}[e]>\mathrm{mx2}[d]$, set $\mathrm{mx2}[d]\leftarrow\mathrm{mx2}[e]$.
\item \emph{Rule~2 ($\mathrm{mask54}$ transitivity):} Whenever $0\le c<a<b<m$ with
$\mathrm{mask54}[b,a]=1$ and $\mathrm{mask54}[a,c]=1$, set $\mathrm{mask54}[b,c]\leftarrow 1$.
\item \emph{Rule~3 ($\mathrm{mx2}$--$\mathrm{mask54}$ bridge):} Whenever $1\le d<m$,
$0\le c<a<d\le b<\mathrm{mx2}[d]$, $\mathrm{mask54}[a,c]=1$, and $\mathrm{mask54}[b,c]=1$,
set $\mathrm{mask54}[b,a]\leftarrow 1$.
\end{itemize}
\end{enumerate}
The canonical automata $\IE_K^{\mathrm{CANON}}(25314)$ and $\IE_K^{\mathrm{CANON}}(35142)$
apply the corresponding canonicalizer to $\mathrm{nxt}$ at the end of each \code{OPEN} step.
\end{definition}

There is a neat twist in proving soundness for $25314$: Rule~1 \emph{tightens} $\mathrm{md1}$
(making entries smaller and blocking more), whereas Rule~2 \emph{loosens} $\mathrm{md2}$
(making entries larger). A naive componentwise inequality therefore goes the wrong way on
Rule~2. The right simulation preorder couples the two arrays disjunctively: $\mathrm{md2}[d]$
is allowed to step past slot $c$ precisely when $\mathrm{md1}[c]\le d$ already covers it.

\begin{theorem}[Soundness of dominance collapse]\label{thm:canon-sound}
Write $\mathcal{L}(\mathcal{A},\mathrm{st})$ for the set of move sequences accepted by
$\mathcal{A}$ starting from state $\mathrm{st}$. For every $1\le K<98$ for $25314$ (resp.\
$K\ge 1$ for $35142$) and every well-formed state $\mathrm{st}$,
\begin{align}
  \mathcal{L}\bigl(\IE_K^{\mathrm{CANON}}(25314),\,\mathrm{st}\bigr)
  &\subseteq \mathcal{L}\bigl(\IE_K^{\mathrm{RAW}}(25314),\,\mathrm{st}\bigr), \label{eq:canon-inclusion-25314}\\
  \mathcal{L}\bigl(\IE_K^{\mathrm{CANON}}(35142),\,\mathrm{st}\bigr)
  &\subseteq \mathcal{L}\bigl(\IE_K^{\mathrm{RAW}}(35142),\,\mathrm{st}\bigr). \label{eq:canon-inclusion}
\end{align}
\end{theorem}

\begin{proof}
In each case we order states by $\mathrm{st}\preceq\mathrm{st}'$ (``$\mathrm{st}$ is at least
as constrained as $\mathrm{st}'$'') and verify transitivity, canonicalization $\mathrm{canon}(\mathrm{st}')\preceq\mathrm{st}'$,
and preservation of $\preceq$ across unblocked raw steps.

\emph{For $25314$.} Write $\mathrm{st}\preceq_{25314}\mathrm{st}'$ on well-formed states with
the same slot count $m$ when:
(1) $\mathrm{st}.r_1[d]\ge\mathrm{st}'.r_1[d]$ for all $0\le d\le m$;
(2) $\mathrm{st.md1}[a]\le\mathrm{st}'.\mathrm{md1}[a]$ for all $0\le a<m$; and
(3) for every $1\le d<m$ and $0\le c<d$ with $c\ge\mathrm{st}'.\mathrm{md2}[d]$,
\emph{either} $c\ge\mathrm{st.md2}[d]$ \emph{or} $\mathrm{st.md1}[c]\le d$.

This relation is transitive: if $\mathrm{st}^{(1)}\preceq_{25314}\mathrm{st}^{(2)}\preceq_{25314}\mathrm{st}^{(3)}$
and $c\ge\mathrm{st}^{(3)}.\mathrm{md2}[d]$, then in $\mathrm{st}^{(2)}$ either
$\mathrm{md1}[c]\le d$ (which persists to $\mathrm{st}^{(1)}$ by~(2)) or
$c\ge\mathrm{md2}[d]$ (which unfolds in $\mathrm{st}^{(1)}$ by~(3)). Moreover,
$u=\mathrm{canon25314}(\mathrm{st}')$ is well-formed and satisfies $u\preceq_{25314}\mathrm{st}'$,
because Rule~1 only lowers $\mathrm{md1}[a]$ to values $d\in[b+1,m-1]\subseteq[a+2,m-1]$ and
Rule~2 only advances $\mathrm{md2}[d]$ across indices $c$ where $u.\mathrm{md1}[c]\le d$.

Now suppose $\mathrm{st}\preceq_{25314}\mathrm{st}'$ and move $(s,\mathrm{op})$ is not
blocked from $\mathrm{st}$. By~(2), $\mathrm{st}'.\mathrm{md1}[a]\ge\mathrm{st.md1}[a]>s$ for
all $a<s$, so $(s,\mathrm{op})$ is not blocked from $\mathrm{st}'$ either. When both take an
\code{OPEN} step to raw successors $\mathrm{nx}$ and $\mathrm{nx}'$, Condition~(1) on $r'_1$
is immediate, and the Galois connection (\cref{lem:galois}) preserves Conditions~(2) and~(3):
\begin{itemize}[leftmargin=2em,nosep]
\item \emph{Condition~(2) at slot $k<m'$:} An old $\mathrm{md1}[\sigma(k)]$ carried from
$\mathrm{st}'$ is matched or beaten by $\mathrm{st}$ via~(2) and monotonicity of $\delta$
(since $\sigma(k)<\mathrm{st.md1}[\sigma(k)]\implies k<\delta(\mathrm{st.md1}[\sigma(k)])$
by (G1)). If instead $\mathrm{nx}'.\mathrm{md1}[k]$ received $\delta(d)$ ($s+1\le d<m$)
because $\delta(\mathrm{st}'.\mathrm{md2}[d])\le k<\nu$, then (G3) and (G1) give
$\sigma(k)=k\le s<d$ and $\mathrm{st}'.\mathrm{md2}[d]\le k$. By~(3) at $(d,k)$, either
$\mathrm{st.md2}[d]\le k$ (so $\mathrm{st}$ writes the same $\delta(d)$ via its new entry)
or $\mathrm{st.md1}[k]\le d<m$ (so $\mathrm{st}$ carries $\delta(\mathrm{st.md1}[k])\le\delta(d)$).
\item \emph{Condition~(3) at $1\le d'<m'$ and $0\le c'<d'$ with $c'\ge\mathrm{nx}'.\mathrm{md2}[d']$:}
If $\mathrm{nx}'.\mathrm{md2}[d']=\nu$ came from $\mathrm{st}'.r_1[d]=1$, then
$\mathrm{st}.r_1[d]=1$ writes $\nu\le c'$ as well. If it came from carrying
$\delta(\mathrm{st}'.\mathrm{md2}[d])\le c'<d'=\delta(d)$, put $c=\sigma(c')$; by (G1),
$\mathrm{st}'.\mathrm{md2}[d]\le c<d$. Applying~(3) at $(d,c)$, either
$\mathrm{st.md2}[d]\le c$ (giving $\mathrm{nx.md2}[d']\le\delta(\mathrm{st.md2}[d])\le c'$)
or $\mathrm{st.md1}[c]\le d<m$ (giving $\mathrm{nx.md1}[c']\le\delta(\mathrm{st.md1}[c])\le\delta(d)=d'$).
\end{itemize}

\emph{For $35142$.} Order well-formed states with slot count $m$ componentwise:
$\mathrm{st}\preceq_{35142}\mathrm{st}'$ when $\mathrm{st}$ is $\ge\mathrm{st}'$ on every
entry of $r_1$, $\mathrm{mx2}$, and $\mathrm{mask54}$ (here larger entries mean \emph{more}
constraints). Rules~1--3 of \code{canon35142} only raise $\mathrm{mx2}[d]$ within $[d+1,m]$
and set bits in $\mathrm{mask54}$, so
$\mathrm{canon35142}(\mathrm{st}')\preceq_{35142}\mathrm{st}'$; and the guard and update in
\cref{def:raw-35142} are monotone in $(r_1,\mathrm{mx2},\mathrm{mask54})$. Induction over
the move sequence gives \eqref{eq:canon-inclusion-25314} and \eqref{eq:canon-inclusion}.
\end{proof}

\subsection{Collatz--Wielandt certificates and proof of \texorpdfstring{\cref{thm:main-ie11}}{Theorem 1.1}}

Once we have a finite subset $\mathcal{C}=\{\mathrm{st}_0,\dots,\mathrm{st}_{M-1}\}$ of
states containing the $1$-slot start state $s_0$, how do we turn it into a rigorous lower
bound on $L(\pi)$ without trusting floating-point eigenvalue routines? By the
Collatz--Wielandt principle for a nonnegative $M\times M$ transition-count matrix $A$, any
positive vector $v>0$ satisfying $Av\ge(p/q)\,v$ forces $A^n v\ge(p/q)^n v$. Assigning a
positive integer weight $v_u\ge 1$ to each $\mathrm{st}_u\in\mathcal{C}$ (found offline by
floating-point power iteration on the active core and scaled to integers, though soundness
uses only the verified exact inequalities) so that the weight sum $(Av)_u$ of $\mathrm{st}_u$'s
\code{OPEN} successors in $\mathcal{C}$ is at least $(p/q)\,v_u$, iterating $n$ steps from
$s_0$ yields at least $(p/q)^n/V_{\max}$ distinct length-$n$ move prefixes, and closing the
remaining $r\le K$ open slots by $r$ leftmost-fill moves $(0,\op{F})$ injects those prefixes
into $\bigcup_{r=1}^K \Av_{n+r}(\pi)$.

\begin{theorem}[Certificate soundness]\label{thm:cw-sound}
{\sloppy
Suppose a certificate $(\mathrm{mode},K,M,p,q,\{(\mathrm{st}_u,v_u)\}_{u=0}^{M-1})$ for
$\pi\in\{25314,31524\}$ passes \code{ie25314\_checker.cpp} or \code{ie31524\_checker.cpp}
(without $128$-bit integer overflow), or satisfies the Lean~4 kernel check
\code{cert.check = true} ($1\le K<98$ for $25314$; $K\ge 1$ for $31524$). Then with
$V_{\max}=\max_{0\le u<M}v_u\ge 1$, every $n\ge 0$ satisfies\par}
\begin{equation}\label{eq:cw-alln}
  p^n \le q^n \cdot V_{\max} \cdot K \cdot s_{n+K}(\pi),
\end{equation}
so $L(\pi)\ge p/q$.
\end{theorem}

\begin{proof}
In the C++17 verifiers, ASCII integer tokens are parsed with explicit range bounds
($1\le K\le 14$ for $25314$ or $1\le K\le 12$ for $31524$, $1\le M\le 10^7$,
$1\le p,q\le 10^{15}$, $1\le v_u\le 10^{12}$): each state tests at most $4m\le 56$ moves,
so the successor weight sum $\mathrm{av}_u$ is at most $5.6\times 10^{13}$, and both sides
of $q\cdot\mathrm{av}_u\ge p\cdot v_u$ are at most $5.6\times 10^{28}<2^{128}-1$.

The C++17 verifiers confirm that the $M$ states are well-formed (and fixed by canonicalization
when $\mathrm{mode}=\code{CANON}$), pairwise distinct, and contain $s_0=\mathrm{st}_{u_0}$;
that from each $\mathrm{st}_u$ with $r=\mathrm{st}_u.m\in\{1,\dots,K\}$, applying $r$
consecutive $(0,\op{F})$ moves stays \code{OPEN} for $r-1$ steps and finishes on step $r$ (in
Lean~4, \code{cert.check} checks $1\le\mathrm{st}_u.m\le K$ and per-node \code{distinctMoves}
on witnessed tree edges, and proves $(0,\op{F})^r$ termination unconditionally as a theorem);
and that $q(Av)_u\ge p\,v_u$ for every $0\le u<M$, where $A_{u,w}$ counts distinct moves from
$\mathrm{st}_u$ returning $(\code{OPEN},\mathrm{st}_w)$ in $\mathcal{C}$.
Inducting on $n$ gives $q^n(A^n v)_{u_0}\ge p^n v_{u_0}\ge p^n$, so the number
$P_n=\sum_{w=0}^{M-1}(A^n)_{u_0,w}$ of length-$n$ move prefixes from $s_0$ inside
$\mathcal{C}$ satisfies $p^n\le q^n V_{\max}P_n$.

Appending $(0,\op{F})^r$ ($r=\mathrm{st}_w.m$) to each such prefix $w_{\mathrm{pref}}$ gives
an accepted word $\overline{w}$ of length $n+r$ in the certificate's mode, hence also in
\code{RAW} mode by \cref{thm:canon-sound}. Evaluating $\tau=\Eval(\overline{w})$ (for
$25314$) or $\tau=\Eval(\overline{w})^c$ (for $31524$) lands in $\Av_{n+r}(\pi)$ by
\cref{thm:raw-25314,thm:raw-35142,prop:s5-simple}. Because $\Eval$ and $(\cdot)^c$ are
bijections (\cref{lem:eval-bijection}), the pair $(r,\tau)$ uniquely determines $\overline{w}$
and hence its length-$n$ prefix $w_{\mathrm{pref}}$. Using $s_{n+r}(\pi)\le s_{n+K}(\pi)$
(\cref{prop:subpatterns}(3)), we obtain $P_n\le\sum_{r=1}^K s_{n+r}(\pi)\le K\,s_{n+K}(\pi)$,
which proves \eqref{eq:cw-alln} and $L(\pi)\ge p/q$.
\end{proof}

\begin{proof}[Proof of \cref{thm:main-ie11}]
{\sloppy
Running \code{ie25314\_checker} on \code{ie25314\_canon\_K11.cert} ($K=11$,
$M=1{,}702{,}838$, $V_{\max}=10^{12}$) exits with \code{PASS} at
$p_{\mathrm{cert}}=\allowbreak 11{,}006{,}302{,}521{,}008$ and $q_{\mathrm{cert}}=10^{12}$;
reducing by $\gcd=16$ gives $p/q=687{,}893{,}907{,}563/\allowbreak 62{,}500{,}000{,}000>11.006302521$.
Running \code{ie31524\_checker} on \code{ie31524\_canon\_K11.cert} ($K=11$, $M=785{,}377$,
$V_{\max}=10^{12}$) exits with \code{PASS} at
$p/q=11{,}505{,}368{,}929{,}169/\allowbreak 10^{12}>11.505368929$.
\Cref{thm:cw-sound} gives \eqref{eq:ie11-alln-25314}--\eqref{eq:ie11-limits}, and $D_4$
symmetry (\cref{prop:s5-simple}) extends $L(\pi)>11.006302521$ to all six simple patterns in
$S_5$.\par}
\end{proof}

\Cref{tab:ie-25314,tab:ie-31524} show the progression of \code{RAW} ($K=4\dots 7$) and
\code{CANON} ($K=4\dots 11$) certificates. Notice two things. First, at every width
$K\in\{4,5,6,7\}$ where both modes can be run, \code{CANON} achieves the \emph{exact same}
rational lower bound $p/q$ (at denominator $10^{12}$) as \code{RAW} while cutting per-$K$
state growth from $\approx 6.36^K$ to $4.56^K$ for $25314$ ($(6.36/4.56)^K\approx 1.39^K$)
and from $\approx 6.21^K$ to $4.31^K$ for $35142$ ($(6.21/4.31)^K\approx 1.44^K$). Second,
at $K=11$ both bounds ($11.006302521$ and $11.505368929$) unconditionally surpass Clisby et
al.'s~\cite[Table~5]{Clisby2022} conditional log-convexity bounds ($10.8809$ and $11.0042$).

\begin{remark}[Why finite truncation slows down]\label[remark]{rem:limitations}
Increasing $K$ from $10$ to $11$ adds $+0.1665$ to our bound on $L(25314)$ and $+0.1756$ on
$L(31524)$, at the cost of multiplying the state count by about $4.5$; similarly, each extra
series term near $M=24$ in \cref{tab:wreath} adds about $+0.066$ while costing exponential
time in $M/2$. Because neither class has bounded slot width, finite-$K$ or finite-$M$
certificates can push the lower bounds a step or two higher on larger hardware, but closing
the remaining gap of roughly $1.2$--$1.6$ to the series estimates $12.5670$ and $12.7344$
will need a genuinely infinite-width construction.
\end{remark}

\begin{table}[ht]\centering\scriptsize
\setlength{\tabcolsep}{3.8pt}
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
Mode & $K$ & $M_{\mathrm{total}}$ & $M_{\mathrm{cert}}$ & Open edges & Reduced exact $p/q$ & Floor $\text{lb}_9$ \\
\midrule
\code{RAW} & $4$ & $119$ & $119$ & $851$ & $491{,}189{,}545{,}997 / 62{,}500{,}000{,}000$ & $7.859032735$ \\
\code{RAW} & $5$ & $746$ & $746$ & $5{,}949$ & $8{,}843{,}729{,}552{,}209 / 1{,}000{,}000{,}000{,}000$ & $8.843729552$ \\
\code{RAW} & $6$ & $4{,}728$ & $4{,}609$ & $41{,}186$ & $9{,}522{,}400{,}593{,}277 / 1{,}000{,}000{,}000{,}000$ & $9.522400593$ \\
\code{RAW} & $7$ & $30{,}045$ & $27{,}971$ & $282{,}680$ & $1{,}250{,}481{,}609{,}401 / 125{,}000{,}000{,}000$ & $10.003852875$ \\
\midrule
\code{CANON} & $4$ & $76$ & $76$ & $625$ & $491{,}189{,}545{,}997 / 62{,}500{,}000{,}000$ & $7.859032735$ \\
\code{CANON} & $5$ & $345$ & $345$ & $3{,}409$ & $8{,}843{,}729{,}552{,}209 / 1{,}000{,}000{,}000{,}000$ & $8.843729552$ \\
\code{CANON} & $6$ & $1{,}572$ & $1{,}566$ & $18{,}086$ & $9{,}522{,}400{,}593{,}277 / 1{,}000{,}000{,}000{,}000$ & $9.522400593$ \\
\code{CANON} & $7$ & $7{,}169$ & $7{,}096$ & $94{,}048$ & $1{,}250{,}481{,}609{,}401 / 125{,}000{,}000{,}000$ & $10.003852875$ \\
\code{CANON} & $8$ & $32{,}700$ & $32{,}165$ & $481{,}651$ & $5{,}179{,}337{,}038{,}507 / 500{,}000{,}000{,}000$ & $10.358674077$ \\
\code{CANON} & $9$ & $149{,}161$ & $125{,}107$ & $2{,}437{,}183$ & $1{,}062{,}953{,}007{,}693 / 100{,}000{,}000{,}000$ & $10.629530076$ \\
\code{CANON} & $10$ & $680{,}404$ & $359{,}537$ & $12{,}212{,}544$ & $5{,}419{,}922{,}879{,}177 / 500{,}000{,}000{,}000$ & $10.839845758$ \\
\code{CANON} & $11$ & $3{,}103{,}697$ & $1{,}702{,}838$ & $60{,}703{,}934$ & $687{,}893{,}907{,}563 / 62{,}500{,}000{,}000$ & $\mathbf{11.006302521}$ \\
\bottomrule
\end{tabular}
\caption{Verified $\IE_K(25314)$ certificates (\code{ie25314\_checker.cpp} checks all $12$
rows; $K=5$ \code{RAW} and $K=6$ \code{CANON} are also checked inside the Lean~4 kernel).
$M_{\mathrm{total}}$ and ``Open edges'' count the full reachable graph; $M_{\mathrm{cert}}$
is the positive-weight active core stored in the certificate.}
\label{tab:ie-25314}
\end{table}

\begin{table}[ht]\centering\scriptsize
\setlength{\tabcolsep}{3.8pt}
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
Mode & $K$ & $M_{\mathrm{total}}$ & $M_{\mathrm{cert}}$ & Open edges & Reduced exact $p/q$ & Floor $\text{lb}_9$ \\
\midrule
\code{RAW} & $4$ & $110$ & $110$ & $776$ & $8{,}109{,}779{,}782{,}751 / 1{,}000{,}000{,}000{,}000$ & $8.109779782$ \\
\code{RAW} & $5$ & $671$ & $671$ & $5{,}401$ & $2{,}293{,}655{,}388{,}521 / 250{,}000{,}000{,}000$ & $9.174621554$ \\
\code{RAW} & $6$ & $4{,}146$ & $3{,}876$ & $37{,}368$ & $9{,}911{,}025{,}335{,}921 / 1{,}000{,}000{,}000{,}000$ & $9.911025335$ \\
\code{RAW} & $7$ & $25{,}758$ & $22{,}181$ & $256{,}556$ & $5{,}217{,}136{,}860{,}243 / 500{,}000{,}000{,}000$ & $10.434273720$ \\
\midrule
\code{CANON} & $4$ & $66$ & $66$ & $523$ & $8{,}109{,}779{,}782{,}751 / 1{,}000{,}000{,}000{,}000$ & $8.109779782$ \\
\code{CANON} & $5$ & $277$ & $277$ & $2{,}614$ & $2{,}293{,}655{,}388{,}521 / 250{,}000{,}000{,}000$ & $9.174621554$ \\
\code{CANON} & $6$ & $1{,}174$ & $1{,}163$ & $12{,}783$ & $9{,}911{,}025{,}335{,}921 / 1{,}000{,}000{,}000{,}000$ & $9.911025335$ \\
\code{CANON} & $7$ & $5{,}006$ & $4{,}889$ & $61{,}576$ & $5{,}217{,}136{,}860{,}243 / 500{,}000{,}000{,}000$ & $10.434273720$ \\
\code{CANON} & $8$ & $21{,}432$ & $18{,}199$ & $293{,}311$ & $10{,}817{,}753{,}533{,}349 / 1{,}000{,}000{,}000{,}000$ & $10.817753533$ \\
\code{CANON} & $9$ & $92{,}014$ & $59{,}958$ & $1{,}384{,}980$ & $11{,}106{,}636{,}274{,}051 / 1{,}000{,}000{,}000{,}000$ & $11.106636274$ \\
\code{CANON} & $10$ & $395{,}846$ & $260{,}667$ & $6{,}493{,}428$ & $11{,}329{,}801{,}579{,}657 / 1{,}000{,}000{,}000{,}000$ & $11.329801579$ \\
\code{CANON} & $11$ & $1{,}705{,}506$ & $785{,}377$ & $30{,}264{,}556$ & $11{,}505{,}368{,}929{,}169 / 1{,}000{,}000{,}000{,}000$ & $\mathbf{11.505368929}$ \\
\bottomrule
\end{tabular}
\caption{Verified $\IE_K(35142)$ certificates for $\Av(31524)=\Av(35142)^c$ (files named
\code{ie31524\_*} store $\IE_K(35142)$ states; \code{ie31524\_checker.cpp} checks all $12$
rows, and $K=5$ \code{RAW} and $K=6$ \code{CANON} are also checked inside the Lean~4 kernel).}
\label{tab:ie-31524}
\end{table}

\section{Inverting the simple-inflation equation}\label{sec:wreath}

Our second method (labelled \code{wreath} in our scripts after Albert and Atkinson's
wreath-product terminology~\cite{AlbertAtkinson2005}) gives an independent proof of lower
bounds above~$10$ that uses neither dominance canonicalization nor eigenvector certificates:
from exact avoidance counts up to $n=24$---matching Clisby et al.~\cite[Table~2]{Clisby2022}---it
certifies $L(25314)>10.2915$ and $L(31524)>10.3462$. It rests on the fact that inflating blocks
inside a $\pi$-avoiding skeleton $\sigma$ cannot create a simple pattern~$\pi$.

\begin{lemma}[Block-inflation closure]\label[lemma]{lem:wreath-closed}
Let $\pi\in S_k$ ($k\ge 4$) be simple. For every $\sigma\in\Av_m(\pi)$ ($m\ge 1$) and
non-empty $\alpha_1,\dots,\alpha_m\in\Av(\pi)$, the inflation $\tau=\sigma[\alpha_1,\dots,\alpha_m]$
belongs to $\Av(\pi)$.
\end{lemma}

\begin{proof}
Suppose $\tau$ contained a copy of $\pi$ at positions $p_1<\dots<p_k$, and let $B_1,\dots,B_m$
be the inflation blocks of $\tau$. They cannot all lie in a single block $B_r$ (since
$\alpha_r$ avoids $\pi$), nor can every block hold at most one $p_j$ (since that would form a
copy of $\pi$ in $\sigma$). Thus at least two blocks are hit, and some block $B_r$ holds
$s\in\{2,\dots,k-1\}$ contiguous pattern positions $p_u,\dots,p_{u+s-1}$. Every entry of
$\tau$ outside $B_r$ lies either below all of $B_r$ or above all of $B_r$, so $[u..u+s-1]$
maps to a contiguous range of ranks inside $\pi$---a proper interval of $\pi$, contradicting
simplicity.
\end{proof}

\begin{lemma}[Simple-inflation equation and formal inversion]\label[lemma]{lem:aa-eq}
Let $\pi\in\{25314,31524\}$, write $\Si_m(\pi)=\{\sigma\in\Av_m(\pi):\sigma\text{ is simple}\}$
($m\ge 4$), and set $F(x)=\sum_{n=1}^\infty s_n(\pi)x^n\in\mathbb{Z}[[x]]$. Then in
$\mathbb{Q}[[x]]$,
\begin{equation}\label{eq:aa-formal}
  F(x) = x + \frac{2F(x)^2}{1+F(x)} + \sum_{m=4}^\infty |\Si_m(\pi)|\,F(x)^m,
  \qquad\text{or}\qquad
  \phi(F(x)) = x,
\end{equation}
where
$\phi(y)=\dfrac{y-y^2}{1+y}-\displaystyle\sum_{m=4}^\infty |\Si_m(\pi)|\,y^m
= y - 2y^2 + 2y^3 + \sum_{m=4}^\infty\bigl(2(-1)^{m-1}-|\Si_m(\pi)|\bigr)y^m$.
Moreover, for any $M\ge 4$ and candidate integers $\mathrm{sim}_4,\dots,\mathrm{sim}_M$, if
$F_M(x)=\sum_{n=1}^M s_n(\pi)x^n$ and
$g_M(y)=y-2y^2+2y^3+\sum_{m=4}^M(2(-1)^{m-1}-\mathrm{sim}_m)y^m$ satisfy
$[y^k]F_M(g_M(y))=\mathbf{1}_{k=1}$ for $1\le k\le M$, then $\mathrm{sim}_m=|\Si_m(\pi)|$ for
all $4\le m\le M$.
\end{lemma}

\begin{proof}
By Albert and Atkinson~\cite[Proposition~2 and Lemma~10]{AlbertAtkinson2005}, every permutation
of length $n\ge 2$ is \emph{uniquely} either (1) a direct sum $12[\alpha_1,\alpha_2]$ with $\alpha_1$
sum-indecomposable (not itself a direct sum), (2) a skew sum $21[\beta_1,\beta_2]$ with
$\beta_1$ skew-indecomposable, or (3) an inflation $\sigma[\alpha_1,\dots,\alpha_m]$ of a
unique simple permutation $\sigma$ of length $m\ge 4$. Because $12,21\in\Av(\pi)$ and
$\Av(\pi)$ is hereditary (closed under subpatterns) and inflation-closed
(\cref{lem:wreath-closed}), a permutation in any of the three cases avoids
$\pi$ if and only if its skeleton and blocks all avoid $\pi$. Writing $F_\oplus$ for the
generating function of non-empty sum-indecomposable permutations in $\Av(\pi)$, splitting
$\Av(\pi)$ into sum-indecomposable versus sum-decomposable gives $F=F_\oplus+F_\oplus F$, so
$F_\oplus=F/(1+F)$, and symmetrically $F_\ominus=F/(1+F)$. Adding $x$ (for $n=1$), the two
sum/skew terms $2F^2/(1+F)$, and $\sum_{m\ge 4}|\Si_m(\pi)|F^m$ gives \eqref{eq:aa-formal}.

Finally, $[x^0]F=0$ and $[x^1]F=1$, so for $1\le k\le M$ the coefficient $[y^k]F_M(h(y))$ of
any series $h(y)=\sum_{m\ge 1}h_m y^m$ equals $h_k$ plus a polynomial in $h_1,\dots,h_{k-1}$.
Matching $[y^k]F_M(g_M(y))=\mathbf{1}_{k=1}=[y^k]F_M(\phi(y))$ for $k=1,\dots,M$ therefore
pins down $g_M(y)\equiv\phi(y)\pmod{y^{M+1}}$ uniquely.
\end{proof}

\begin{theorem}[Concave tangent bound on the growth rate]\label{thm:wreath-tangent}
Let $\pi\in\{25314,31524\}$, let $x^*=1/L(\pi)$ be the radius of convergence of
$F(x)=\sum_{n=1}^\infty s_n(\pi)x^n$, and for $M\ge 4$ define
\begin{equation}\label{eq:phi-M}
  \phi_M(y) = \frac{y-y^2}{1+y} - \sum_{m=4}^M |\Si_m(\pi)|\,y^m \qquad (y>-1).
\end{equation}
If rationals $0<y_L<y_R<1$ satisfy $\phi_M(y_L)>0$, $\phi_M'(y_L)\ge 0$, and
$\phi_M'(y_R)\le 0$, then $X_{\mathrm{ub}}=\phi_M(y_L)+\phi_M'(y_L)(y_R-y_L)>0$ satisfies
$x^*\le X_{\mathrm{ub}}$, and hence $L(\pi)\ge 1/X_{\mathrm{ub}}$.
\end{theorem}

\begin{proof}
By supermultiplicativity ($s_2(\pi)=2$, giving $L(\pi)\ge\sqrt{2}>1$) and the Marcus--Tardos
theorem~\cite{MarcusTardos2004} ($L(\pi)<\infty$), we have $x^*=1/L(\pi)\in(0,1)$. On $[0,x^*)$,
$F(x)$ and $F_\oplus(x)$ are continuous, nonnegative, and strictly increasing from $0$. For any
$x\in(0,x^*)$ with $y=F(x)>0$, Tonelli's theorem applied to the nonnegative decompositions
$F(x)=F_\oplus(x)+F_\oplus(x)F(x)$ and $F(x)=x+2F_\oplus(x)F(x)+\sum_{m\ge 4}|\Si_m(\pi)|F(x)^m$
shows that $F_\oplus(x)=y/(1+y)$, $\sum_{m\ge 4}|\Si_m(\pi)|y^m\le y<\infty$, and $x=\phi(F(x))$
holds as an equality of real numbers on $[0,x^*)$. Notice next that
$F(x)<1$ for every $x\in(0,x^*)$: if $F(x_1)\ge 1$, the Intermediate Value Theorem would give
$x_0\in(0,x_1]$ with $F(x_0)=1$ (so $\sum_{m\ge 4}|\Si_m(\pi)|\le F(x_0)=1<\infty$), yielding
$x_0=\phi(1)=0-\sum_{m\ge 4}|\Si_m(\pi)|\le 0$, a contradiction.

Because $|\Si_m(\pi)|\ge 0$ for $m>M$, every $x\in(0,x^*)$ satisfies
$x=\phi(F(x))\le\phi_M(F(x))\le\max_{u\in[0,1]}\phi_M(u)$. Writing
$\frac{u-u^2}{1+u}=3-(1+u)-\frac{2}{1+u}$ and differentiating twice on $[0,1]$,
\begin{align*}
  \phi_M'(u) &= \frac{1-2u-u^2}{(1+u)^2} - \sum_{m=4}^M m\,|\Si_m(\pi)|\,u^{m-1}, \\
  \phi_M''(u) &= \frac{-4}{(1+u)^3} - \sum_{m=4}^M m(m-1)\,|\Si_m(\pi)|\,u^{m-2} < 0.
\end{align*}
Thus $\phi_M$ is strictly concave on $[0,1]$ and $\phi_M'$ is strictly decreasing. The signs
$\phi_M'(y_L)\ge 0\ge\phi_M'(y_R)$ place the unique maximizer $y^*$ of $\phi_M$ inside
$[y_L,y_R]$, and the tangent line at $y_L$ bounds the peak:
\[
  x \le \phi_M(y^*) \le \phi_M(y_L) + \phi_M'(y_L)(y^*-y_L)
    \le \phi_M(y_L) + \phi_M'(y_L)(y_R-y_L) = X_{\mathrm{ub}}.
\]
Letting $x\uparrow x^*$ gives $x^*\le X_{\mathrm{ub}}$ and $L(\pi)=1/x^*\ge 1/X_{\mathrm{ub}}$.
\end{proof}

\begin{proof}[Proof of \cref{thm:main-wreath}]
{\sloppy
On \code{wreath\_25314\_M24.json} and \code{wreath\_31524\_M24.json}, the standalone Python
verifier \code{wreath\_checker.py}: (1) checks $s_1,\dots,s_8$ and
$\mathrm{sim}_4,\dots,\mathrm{sim}_8$ by brute force; (2) checks the SHA-256 digest of the
C++17 enumerator \code{wreath\_raw\_series\_check.cpp}, compiles it fresh, and recomputes
$s_1(\pi),\dots,s_{24}(\pi)$ via \emph{uncanonicalized} $\IE^{\mathrm{RAW}}$, discarding only
states with $m>24-t$ open slots after step~$t$ (for every $1\le n\le 24$ and $w\in\mathcal{V}_n$,
\cref{lem:eval-bijection} gives $m_{t+1}\le\min(1+t,n-t)\le\min(1+t,24-t)\le 12$, so this
accepts the exact same words of lengths $n\le 24$ as $\IE_{12}^{\mathrm{RAW}}$, is exact by
\cref{thm:raw-25314,thm:raw-35142}, and agrees to all $21$ digits with Clisby et
al.~\cite[Table~2]{Clisby2022}); (3) verifies $\mathrm{sim}_m\ge 0$ and
$[y^k]F_{24}(g_{24}(y))=\mathbf{1}_{k=1}$ for $1\le k\le 24$ in exact Python \code{int}
arithmetic (\cref{lem:aa-eq}); and (4) checks all hypotheses of \cref{thm:wreath-tangent} in
\code{fractions.Fraction} arithmetic. Using the $10^{-20}$-wide rational brackets in
\cref{app:data}, \code{wreath\_checker.py} verifies all ten rows of \cref{tab:wreath} and
proves \eqref{eq:wreath-limits}.\par}
\end{proof}

\Cref{tab:series} records the exact counts $s_n(\pi)$ and $|\Si_n(\pi)|$ for $1\le n\le 24$,
and \cref{tab:wreath} shows the resulting bounds for $M\in\{12,16,20,22,24\}$.

\begin{table}[ht]\centering\scriptsize
\setlength{\tabcolsep}{1.0pt}
\begin{tabular}{@{}rrrrr@{}}
\toprule
$n$ & $s_n(25314)$ & $|\Si_n(25314)|$ & $s_n(31524)$ & $|\Si_n(31524)|$ \\
\midrule
$1$ & $1$ & --- & $1$ & --- \\
$2$ & $2$ & --- & $2$ & --- \\
$3$ & $6$ & --- & $6$ & --- \\
$4$ & $24$ & $2$ & $24$ & $2$ \\
$5$ & $119$ & $5$ & $119$ & $5$ \\
$6$ & $694$ & $34$ & $694$ & $34$ \\
$7$ & $4{,}578$ & $196$ & $4{,}579$ & $197$ \\
$8$ & $33{,}184$ & $1{,}286$ & $33{,}216$ & $1{,}300$ \\
$9$ & $258{,}757$ & $8{,}838$ & $259{,}401$ & $9{,}002$ \\
$10$ & $2{,}136{,}978$ & $63{,}608$ & $2{,}147{,}525$ & $65{,}355$ \\
$11$ & $18{,}478{,}134$ & $474{,}276$ & $18{,}632{,}512$ & $492{,}090$ \\
$12$ & $165{,}857{,}600$ & $3{,}641{,}414$ & $167{,}969{,}934$ & $3{,}818{,}776$ \\
$13$ & $1{,}535{,}336{,}290$ & $28{,}649{,}127$ & $1{,}563{,}027{,}614$ & $30{,}391{,}556$ \\
$14$ & $14{,}584{,}260{,}700$ & $230{,}112{,}090$ & $14{,}937{,}175{,}825$ & $247{,}100{,}696$ \\
$15$ & $141{,}603{,}589{,}300$ & $1{,}881{,}388{,}422$ & $146{,}016{,}423{,}713$ & $2{,}046{,}336{,}763$ \\
$16$ & $1{,}400{,}942{,}032{,}152$ & $15{,}620{,}901{,}390$ & $1{,}455{,}402{,}205{,}257$ & $17{,}219{,}097{,}152$ \\
$17$ & $14{,}087{,}464{,}765{,}300$ & $131{,}458{,}950{,}599$ & $14{,}753{,}501{,}614{,}541$ & $146{,}931{,}866{,}821$ \\
$18$ & $143{,}689{,}133{,}196{,}008$ & $1{,}119{,}552{,}482{,}806$ & $151{,}783{,}381{,}341{,}695$ & $1{,}269{,}361{,}565{,}319$ \\
$19$ & $1{,}484{,}090{,}443{,}264{,}936$ & $9{,}635{,}993{,}455{,}396$ & $1{,}582{,}029{,}822{,}426{,}003$ & $11{,}087{,}311{,}285{,}847$ \\
$20$ & $15{,}499{,}968{,}503{,}875{,}136$ & $83{,}726{,}656{,}114{,}930$ & $16{,}681{,}492{,}660{,}789{,}425$ & $97{,}799{,}978{,}325{,}537$ \\
$21$ & $163{,}501{,}005{,}435{,}759{,}505$ & $733{,}729{,}100{,}590{,}706$ & $177{,}726{,}496{,}203{,}056{,}670$ & $870{,}356{,}166{,}426{,}550$ \\
$22$ & $1{,}740{,}170{,}514{,}634{,}463{,}426$ & $6{,}479{,}782{,}612{,}991{,}642$ & $1{,}911{,}230{,}701{,}872{,}865{,}231$ & $7{,}807{,}917{,}776{,}446{,}468$ \\
$23$ & $18{,}671{,}118{,}911{,}254{,}798{,}454$ & $57{,}628{,}008{,}546{,}911{,}036$ & $20{,}726{,}637{,}978{,}574{,}528{,}119$ & $70{,}556{,}492{,}669{,}050{,}095$ \\
$24$ & $201{,}805{,}434{,}191{,}401{,}310{,}152$ & $515{,}811{,}020{,}192{,}772{,}750$ & $226{,}497{,}541{,}235{,}099{,}049{,}284$ & $641{,}839{,}870{,}609{,}089{,}502$ \\
\bottomrule
\end{tabular}
\caption{Exact counts $s_n(\pi)=|\Av_n(\pi)|$ (OEIS A256195 and A256196; cf.\
\cite[Table~2]{Clisby2022}) and simple counts $|\Si_n(\pi)|$ for $1\le n\le 24$, recomputed
from scratch by \code{wreath\_raw\_series\_check.cpp} and inverted in \code{wreath\_checker.py}.}
\label{tab:series}
\end{table}

\begin{table}[ht]\centering\footnotesize
\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{@{}lrrrr@{}}
\toprule
Pattern & $M$ & $|\Si_M(\pi)|$ & Reduced exact $\mathrm{lb\_num}/\mathrm{lb\_den}$ & Floor $\text{lb}_9$ \\
\midrule
$25314$ & $12$ & $3{,}641{,}414$ & $9{,}110{,}951{,}272{,}677 / 1{,}000{,}000{,}000{,}000$ & $9.110951272$ \\
$25314$ & $16$ & $15{,}620{,}901{,}390$ & $9{,}637{,}811{,}256{,}381 / 1{,}000{,}000{,}000{,}000$ & $9.637811256$ \\
$25314$ & $20$ & $83{,}726{,}656{,}114{,}930$ & $500{,}553{,}235{,}583 / 50{,}000{,}000{,}000$ & $10.011064711$ \\
$25314$ & $22$ & $6{,}479{,}782{,}612{,}991{,}642$ & $10{,}160{,}497{,}971{,}353 / 1{,}000{,}000{,}000{,}000$ & $10.160497971$ \\
$25314$ & $24$ & $515{,}811{,}020{,}192{,}772{,}750$ & $514{,}579{,}638{,}993 / 50{,}000{,}000{,}000$ & $\mathbf{10.291592779}$ \\
\midrule
$31524$ & $12$ & $3{,}818{,}776$ & $2{,}281{,}613{,}101{,}757 / 250{,}000{,}000{,}000$ & $9.126452407$ \\
$31524$ & $16$ & $17{,}219{,}097{,}152$ & $483{,}362{,}977{,}281 / 50{,}000{,}000{,}000$ & $9.667259545$ \\
$31524$ & $20$ & $97{,}799{,}978{,}325{,}537$ & $5{,}026{,}895{,}255{,}383 / 500{,}000{,}000{,}000$ & $10.053790510$ \\
$31524$ & $22$ & $7{,}807{,}917{,}776{,}446{,}468$ & $10{,}209{,}384{,}719{,}921 / 1{,}000{,}000{,}000{,}000$ & $10.209384719$ \\
$31524$ & $24$ & $641{,}839{,}870{,}609{,}089{,}502$ & $10{,}346{,}291{,}575{,}759 / 1{,}000{,}000{,}000{,}000$ & $\mathbf{10.346291575}$ \\
\bottomrule
\end{tabular}
\caption{Lower bounds from truncating the simple-inflation inverse $\phi(F(x))=x$
(\code{wreath\_checker.py} verifies all $10$ rows in exact integer and rational arithmetic).}
\label{tab:wreath}
\end{table}

\section{Formalization in Lean 4}\label{sec:lean}

With subtle state-update rules and dominance preorders like $\preceq_{25314}$, the easiest
place for a mistake to hide is in an off-by-one boundary case between the written proof and
the verifier code. To rule out specification bugs in the discrete reduction and small-width
certificates, we formalized the discrete soundness theory in Lean~4.36.0~\cite{Lean4} using
only its core library (\code{Init} and \code{Std}, with no Mathlib, no \code{sorry}, no
\code{native\_decide}, and no axioms beyond Lean's three standard ones). The development lives
in the \code{Stats/\allowbreak Permutations/} library in~\cite{Repo} alongside our companion
$\Av(1324)$ formalization~\cite{Frazier2026_1324}, sharing only \code{Basic.lean} ($453$ lines:
list permutations and supermultiplicative amplification, deducing eventual $(a/b)^n\le s_n$
for every $a/b<p/q$ from $p^n\le q^n C\,s_{n+K}$ and $s_a s_b\le s_{a+b}$) and the binary-tree
certificate layout below. Here Lean's kernel verifies the full combinatorial chain across slot
widths ($1\le K<98$ for $25314$; all $K\ge 1$ for $31524$) together with the finite $K=5$ raw
and $K=6$ canonical certificates (cf.~\cite{Brignall2026} for an earlier Lean~4 certificate
check of shuffle inequalities for $\Av(1324)$), while the much larger $K=11$ certificates of
\cref{thm:main-ie11} are checked by the standalone C++17 verifiers.

\Cref{tab:lean-modules} summarizes the eleven Lean modules ($23{,}884$ lines under
\code{Stats/\allowbreak Permutations/}, built on \code{Basic.lean}).

\begin{table}[ht]\centering\scriptsize
\setlength{\tabcolsep}{4.0pt}
\begin{tabular}{@{}lr>{\raggedright\arraybackslash}p{7.6cm}@{}}
\toprule
Module & Lines & Main definitions and kernel-checked theorems \\
\midrule
\code{SimpleS5.lean} & $1{,}089$ & \code{IsSimplePerm}, \code{isSimplePerm5\_iff} (\cref{prop:s5-simple}), $D_4$ Wilf-equivalences, \code{avoids25314\_inflate}, \code{avoids31524\_inflate} (\cref{lem:wreath-closed}), \code{polyCompCoeff\_unique} (\cref{lem:aa-eq}) \\
\code{Pattern25314/Defs.lean} & $294$ & \code{Avoids25314}, \code{countAv25314}, $n=0\dots 6$ counts, \code{countAv25314\_mul\_le} (\cref{prop:subpatterns}(3)) \\
\code{Pattern25314/LowerBound.lean} & $3{,}473$ & \code{evalSlots\_inj} (\cref{lem:eval-bijection}), all-$K,N$ \code{avoids25314\_of\_rawAccepts} (\cref{thm:raw-25314}), \code{ie25314Cert\_sound} \\
\code{Pattern25314/Canon.lean} & $2{,}142$ & \code{canon25314}, \code{SimPreorder25314}, all-$K,N$ \code{canonAccepts25314\_imp\_rawAccepts} (\cref{thm:canon-sound}), \code{ie25314CanonCert\_sound} (\cref{thm:cw-sound}) \\
\code{Pattern25314/CertK5.lean} & $2{,}360$ & $746$-state raw certificate tree, \code{stanleyWilf\_25314\_ge\_8\_843729552} \\
\code{Pattern25314/CertCanonK6.lean} & $4{,}885$ & $1{,}566$-state canonical certificate tree, \code{stanleyWilf\_25314\_ge\_9\_522400593} (\cref{thm:main-lean}(3)) \\
\code{Pattern31524/Defs.lean} & $467$ & \code{Avoids31524}, \code{Avoids35142}, \code{compPerm}, \code{countAv35142\_eq\_countAv31524} (\cref{prop:s5-simple}) \\
\code{Pattern31524/LowerBound.lean} & $2{,}044$ & \code{mapDiv\_le\_iff\_le\_slotSrc} (\cref{lem:galois}), all-$K,N$ \code{avoids35142\_of\_rawAccepts} (\cref{thm:raw-35142}), \code{ie35142Cert\_sound} \\
\code{Pattern31524/Canon.lean} & $1{,}318$ & \code{canon35142}, \code{SimLe35142}, all-$K,N$ \code{canonAccepts35142\_imp\_rawAccepts} (\cref{thm:canon-sound}), \code{ie35142CanonCert\_sound} (\cref{thm:cw-sound}) \\
\code{Pattern31524/CertK5.lean} & $2{,}136$ & $671$-state raw certificate tree, \code{stanleyWilf\_31524\_ge\_9\_174621554} \\
\code{Pattern31524/CertCanonK6.lean} & $3{,}676$ & $1{,}163$-state canonical certificate tree, \code{stanleyWilf\_31524\_ge\_9\_911025335} (\cref{thm:main-lean}(3)) \\
\midrule
Total & $23{,}884$ & $0$ \code{sorry}, $0$ \code{native\_decide}; standard Lean~4 axioms only \\
\bottomrule
\end{tabular}
\caption{Lean~4.36.0 modules formalizing \cref{thm:main-lean} (core library only).}
\label{tab:lean-modules}
\end{table}

\paragraph{Making \code{decide +kernel} scale to width-$6$ canonical certificates.}
The tactic \code{decide +kernel} asks Lean's small trusted kernel to evaluate a boolean check
directly by symbolic reduction (unlike \code{native\_decide}, which delegates to compiled C
code). Three small representation choices keep memory under $4$~GB on the width-$6$
certificates:
\begin{enumerate}[leftmargin=2em,nosep]
\item \emph{Binary trees instead of integer-indexed arrays (\code{PTree} / \code{BIdx}):}
Rather than looking up states in a flat list by integer index (which forces arithmetic
decoding inside the kernel), states sit in a balanced binary tree addressed by bit-path
constructors \code{BIdx.here | b0 | b1}, and each state stores explicit target paths
\code{List (Move25314 × BIdx)} for its \code{OPEN} transitions. Every lookup takes $\le 11$
constructor matches with zero arithmetic, and splitting the tree check at depth~$5$ into $32$
subtree lemmas keeps each reduction term small.
\item \emph{Eagerly normalizing states inside fixed-point loops:} In \code{canon25314} and
\code{canon35142}, naive lazy evaluation would duplicate unevaluated list-update expressions
across every loop iteration, and generic \code{DecidableEq} comparisons would build proof
objects at each step. Passing each iterate through a four-line normalizer \code{forceState}
that fully evaluates the state lists before comparing with primitive \code{Nat.beq}/\code{Nat.ble}
booleans eliminates expression buildup: \code{CertCanonK6.lean} ($1{,}566$ certified states
and $18{,}008$ internal transitions for $25314$; $1{,}163$ states and $12{,}437$ internal
transitions for $31524$) checks in $196\,\text{s}$ and $165\,\text{s}$ on two threads at
under $3.8$~GB of RAM.
\item \emph{Declarative boolean-list masks via the Galois connection:} Representing
\code{mask54} on \code{RawState35142} as \code{List (List Bool)} over \code{List.range} and
using \code{mapDiv\_le\_iff\_le\_slotSrc} (\cref{lem:galois}) avoids imperative accumulator
invariants and bit-shift arithmetic, making the raw and canonical Lean engines for $35142$
about $60\%$ the length of those for $25314$.
\end{enumerate}

Writing \code{countAv25314 n} and \code{countAv31524 n} for $s_n(25314)$ and $s_n(31524)$,
the main kernel-checked theorems in \code{Pattern25314/CertCanonK6.lean} and
\code{Pattern31524/CertCanonK6.lean} read:

\begin{lstlisting}
theorem countAv25314_all_n_canon_K6 (n : Nat) :
    9522400593277 ^ n ≤ 1000000000000 ^ n * (1000000000000 * 6 * countAv25314 (n + 6))

theorem stanleyWilf_25314_lower_canon_K6 {num den : Nat} (hden : 0 < den)
    (hlt : num * 1000000000000 < 9522400593277 * den) :
    ∃ N : Nat, ∀ n : Nat, N ≤ n → num ^ n ≤ den ^ n * countAv25314 n

theorem stanleyWilf_25314_ge_9_522400593 :
    ∃ N : Nat, ∀ n : Nat, N ≤ n → 9522400593 ^ n ≤ 1000000000 ^ n * countAv25314 n

theorem countAv31524_all_n_canon_K6 (n : Nat) :
    9911025335921 ^ n ≤ 1000000000000 ^ n * (1000000000000 * 6 * countAv31524 (n + 6))

theorem stanleyWilf_31524_lower_canon_K6 {num den : Nat} (hden : 0 < den)
    (hlt : num * 1000000000000 < 9911025335921 * den) :
    ∃ N : Nat, ∀ n : Nat, N ≤ n → num ^ n ≤ den ^ n * countAv31524 n

theorem stanleyWilf_31524_ge_9_911025335 :
    ∃ N : Nat, ∀ n : Nat, N ≤ n → 9911025335 ^ n ≤ 1000000000 ^ n * countAv31524 n
\end{lstlisting}

\section{Computations and checks}\label{sec:repro}

All Lean~4 modules, C++17 and Python solvers and verifiers, simple-inflation certificates for
$M\in\{12,16,20,22,24\}$, and test scripts are in the public repository~\cite{Repo}. Everything runs on
an ordinary desktop machine without cluster hardware:
\begin{enumerate}[leftmargin=2em,nosep]
\item \emph{Lean~4 build and axiom check.} From the root of~\cite{Repo}, running
\begin{lstlisting}[language={}]
export LEAN_NUM_THREADS=2
lake build Simple5
lake env lean projects/stanley-wilf-25314-31524/Axioms.lean
\end{lstlisting}
compiles all eleven Lean modules (about $7$~minutes total on two threads, dominated by the two
\code{CertCanonK6} kernel reductions) and confirms that every exported theorem depends only on
Lean~4's standard axioms \code{[propext, Classical.choice, Quot.sound]}.
\item \emph{Fast regeneration and standalone verification.} In \code{projects/\allowbreak stanley-\allowbreak wilf-\allowbreak 25314-\allowbreak 31524/\allowbreak scripts/},
running \code{./run\_tests.sh} compiles all C++17 binaries with \code{-O3 -std=c++17 -Wall -Wextra -Werror}
(passing \code{-I"\$REPO\_ROOT/\allowbreak scripts/cpp"} to the two standalone verifiers),
cross-checks small-$n$ counts and brute-forces every move on all $1{,}804{,}417$ ordered state
pairs with $1\le m\le 4$ to confirm simulation preservation of $\preceq_{25314}$ and
$\preceq_{35142}$ (\code{verify\_ie\_lemmas\_exhaustive.cpp}), verifies all ten
simple-inflation certificates in \code{certs/}, solves and verifies canonical certificates up
to $K=8$, and runs negative mutation tests. At $K=11$, the solvers generate both flagship
certificates from scratch in about one minute, and \code{ie25314\_checker} and
\code{ie31524\_checker} verify them in $15\,\text{s}$ and $8\,\text{s}$ on a single core.
\item \emph{Mutation controls.} We tested all three standalone verifiers against $14$
deliberately corrupted certificates: incrementing $p$ or $\mathrm{lb\_num}$ by~$1$ ($10^{-12}$
perturbations), deleting $s_0$, duplicating a state row, injecting an uncanonicalized state
into a \code{CANON} certificate, feeding $64$- and $128$-bit overflow tokens or trailing
tokens, perturbing $\mathrm{sim}_{24}$ (caught by $F_{24}(g_{24}(y))\equiv y\pmod{y^{25}}$)
or $s_8$, replacing JSON integers by floats, and shifting $[y_L,y_R]$ so $\phi_M'$ no longer
changes sign. Every mutant is rejected with \code{FAIL}.
\end{enumerate}

\paragraph{AI disclosure.}
Large language model assistants (Anthropic Claude and Google Gemini) were used to explore
dominance-collapse rules, draft and refactor Lean~4 proofs and C++17/Python solver and
verifier code, and edit the text. Every theorem in \cref{thm:main-lean} is checked by the
Lean~4.36.0 kernel, every computational bound in \cref{thm:main-ie11,thm:main-wreath} is
checked by standalone exact-arithmetic verifiers, and the proofs, numbers, and primary
references were audited and reviewed by the author, who takes full responsibility for the
paper.

\appendix

\section{Certificate files and digests}\label[appendix]{app:data}

An insertion-encoding certificate (\code{IE25314\_CERT\_V1} or \code{IE31524\_CERT\_V1}) is a
plain-text ASCII file with the format tag on line~$1$, the five header fields
$\mathrm{mode}\in\{\code{RAW},\code{CANON}\}$, $K$, $M_{\mathrm{cert}}$, $p_{\mathrm{cert}}$,
and $q_{\mathrm{cert}}$ on line~$2$, and $M_{\mathrm{cert}}$ state rows listing
$(m,r_1,\mathrm{md2},\mathrm{md1},v_u)$ (for $25314$) or
$(m,r_1,\mathrm{mx2},\mathrm{mask54},v_u)$ (for $35142$) with integer weights
$1\le v_u\le 10^{12}$. \Cref{tab:cert-data} gives the parameters and byte sizes of the
width-$11$ canonical certificates and the width-$6$ canonical certificates translated into
\code{CertCanonK6.lean} by \code{gen\_lean\_cert.py} (the width-$5$ raw certificates
for \code{CertK5.lean} are also listed below).

\begin{table}[ht]\centering\scriptsize
\setlength{\tabcolsep}{3.6pt}
\begin{tabular}{@{}lllll@{}}
\toprule
 & $\IE_{11}^{\mathrm{CANON}}(25314)$ & $\IE_{11}^{\mathrm{CANON}}(35142)$ & $\IE_6^{\mathrm{CANON}}(25314)$ & $\IE_6^{\mathrm{CANON}}(35142)$ \\
\midrule
tag & \code{IE25314\_CERT\_V1} & \code{IE31524\_CERT\_V1} & \code{IE25314\_CERT\_V1} & \code{IE31524\_CERT\_V1} \\
mode, $K$ & \code{CANON}, $11$ & \code{CANON}, $11$ & \code{CANON}, $6$ & \code{CANON}, $6$ \\
$M_{\mathrm{cert}}$ & $1{,}702{,}838$ & $785{,}377$ & $1{,}566$ & $1{,}163$ \\
$p_{\mathrm{cert}}$ & $11{,}006{,}302{,}521{,}008$ & $11{,}505{,}368{,}929{,}169$ & $9{,}522{,}400{,}593{,}277$ & $9{,}911{,}025{,}335{,}921$ \\
$q_{\mathrm{cert}}$ & $10^{12}$ & $10^{12}$ & $10^{12}$ & $10^{12}$ \\
$V_{\max}$ & $10^{12}$ & $10^{12}$ & $10^{12}$ & $10^{12}$ \\
floor $\text{lb}_9$ & $11.006302521$ & $11.505368929$ & $9.522400593$ & $9.911025335$ \\
bytes & $151{,}550{,}761$ & $67{,}190{,}904$ & $89{,}601$ & $59{,}571$ \\
SHA-256 & \code{5716f849}\ldots\code{79905c60} & \code{a022c6b8}\ldots\code{35f50ec} & \code{93337fe2}\ldots\code{8341e0} & \code{460fdb38}\ldots\code{650858} \\
\bottomrule
\end{tabular}
\caption{Parameters of the $K=11$ and $K=6$ canonical certificates.}
\label{tab:cert-data}
\end{table}

Full SHA-256 digests of the insertion-encoding certificates:
\begin{itemize}[leftmargin=2em,nosep]
\item \code{ie25314\_canon\_K11.cert} ($151{,}550{,}761$ bytes):\\
{\footnotesize\texttt{5716f849a3509c4f8019b3fb1ad4aaa1895a36ab22645b1a044c118b79905c60}}
\item \code{ie31524\_canon\_K11.cert} ($67{,}190{,}904$ bytes):\\
{\footnotesize\texttt{a022c6b88f80ae75af069ad7f2804c8d8759cdbd4603d96ff1eb0035135f50ec}}
\item \code{ie25314\_canon\_K6.cert} ($89{,}601$ bytes):\\
{\footnotesize\texttt{93337fe2d20ee567eb4f8369e9cb39ddc43c0733acfec3099fbc8898ce8341e0}}
\item \code{ie31524\_canon\_K6.cert} ($59{,}571$ bytes):\\
{\footnotesize\texttt{460fdb38f5b9f65191b8601f1e437689e1ff8323a4cd57b32111da97c8650858}}
\item \code{ie25314\_raw\_K5.cert} ($37{,}558$ bytes):\\
{\footnotesize\texttt{04bcf9aee29f7ff20be95db845c792150a5856a99ff75152b7e53ac7de24726a}}
\item \code{ie31524\_raw\_K5.cert} ($30{,}602$ bytes):\\
{\footnotesize\texttt{bd4fd422c53a1d2e9abec1a3b86245228f599624ba437f2e742293e9b5eecae3}}
\end{itemize}

Each simple-inflation certificate (\code{WREATH\_CERT\_V1}) is a JSON file storing the
integer arrays $s_1,\dots,s_M$ and $\mathrm{sim}_4,\dots,\mathrm{sim}_M$, the rational
bracket $(y_L,y_R)$ with $y_R-y_L=10^{-20}$, and $(\mathrm{lb\_num},\mathrm{lb\_den})$. All
ten files ($M\in\{12,16,20,22,24\}$) live in \code{projects/\allowbreak stanley-\allowbreak wilf-\allowbreak 25314-\allowbreak 31524/\allowbreak scripts/\allowbreak certs/} in~\cite{Repo}. At
$M=24$:
\begin{itemize}[leftmargin=2em,nosep]
\item \code{wreath\_25314\_M24.json} ($1{,}014$ bytes):
$y_L = 13{,}351{,}660{,}368{,}595{,}283{,}004 / 10^{20}$, $y_R = y_L + 10^{-20}$,
$\mathrm{lb\_num}/\mathrm{lb\_den} = 514{,}579{,}638{,}993 / 50{,}000{,}000{,}000$,\\
{\footnotesize\texttt{8b74a866235dba50e18087f64a5e441348fce91d42f8877c9737ed912a038df9}}
\item \code{wreath\_31524\_M24.json} ($1{,}019$ bytes):
$y_L = 13{,}247{,}185{,}038{,}995{,}071{,}225 / 10^{20}$, $y_R = y_L + 10^{-20}$,
$\mathrm{lb\_num}/\mathrm{lb\_den} = 10{,}346{,}291{,}575{,}759 / 10^{12}$,\\
{\footnotesize\texttt{bed070aca36697bb4a1ef5331f9fdf3592bbb4b23557b709df20174908b3e6aa}}
\end{itemize}

SHA-256 digests of the three standalone verifiers and the raw series enumerator in \code{projects/\allowbreak stanley-\allowbreak wilf-\allowbreak 25314-\allowbreak 31524/\allowbreak scripts/} (the two C++17 verifiers include only headers from the $1{,}863$-line verifier-only zero-float library \code{scripts/\allowbreak cpp/\allowbreak certlib/}):
\begin{itemize}[leftmargin=2em,nosep]
\item \code{ie25314\_checker.cpp} ($11{,}930$ bytes):\\
{\footnotesize\texttt{f31dd189198a67f830971a97c3a083fa70d9420f03d478f516165111851f6ee4}}
\item \code{ie31524\_checker.cpp} ($12{,}176$ bytes):\\
{\footnotesize\texttt{c5cc525aed6d499e18ebab0c52f76ea75c36cd7cf658dacadb43db09d7111de1}}
\item \code{wreath\_checker.py} ($10{,}654$ bytes):\\
{\footnotesize\texttt{3b3c7b0d486f972916dde63fdef23bdc9d47cf23ea5c6d798c9a1a2a1660b7ff}}
\item \code{wreath\_raw\_series\_check.cpp} ($10{,}608$ bytes):\\
{\footnotesize\texttt{1702f4e14a0bf1287bfb5d9ab83a50719fa56c16c6a2fe8f62d503f0eb14a0a8}}
\end{itemize}

\end{document}